\documentclass[11pt]{amsart}
\usepackage[
  textheight=9in,
  textwidth=7in,
  centering
]{geometry}

\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{amsmath}
\usepackage{mathrsfs}
\usepackage{amsbsy}
\usepackage{bm}
\usepackage{mathtools}
\usepackage{array}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{booktabs}
\usepackage[noadjust]{cite}
\usepackage{hyperref}
\usepackage[noabbrev,capitalise,nameinlink]{cleveref}
\newcommand{\EC}[1]{\bgroup\color{red}#1\egroup}

\hypersetup{hidelinks}

\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{problem}[theorem]{Problem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem*{theorem*}{Theorem}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\crefname{hypothesis}{Hypothesis}{Hypotheses}
\crefname{conjecture}{Conjecture}{Conjectures}

\newcommand{\K}{\mathcal K}
\newcommand{\Ltwo}{L_{2'}}
\newcommand{\CC}{\mathcal C}
\DeclareMathOperator{\Inv}{Inv}
\DeclareMathOperator{\Syl}{Syl}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\PSL}{PSL}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\Out}{Out}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\dfn}[1]{\emph{#1}}

\begin{document}
\title[]{The Unbalanced Group Theorem}
\author{Axiom Math}

\begin{abstract}
The classification of finite simple groups (CFSG) identifies the basic building blocks of all finite groups. It grew from nineteenth-century work of Galois and Jordan into a collective effort involving many mathematicians, with Gorenstein playing a central organizing role. Its proof is a vast network of interdependent results such as the Feit--Thompson odd-order theorem, the signalizer functor theorem, and Aschbacher's classical involution theorem. The original papers make up the first-generation proof. The second-generation treatment, initiated by Gorenstein, Lyons, and Solomon, reorganizes and simplifies much of this work.

A key structural result in the first-generation program is the Unbalanced Group Theorem (UGT). Under the inductive hypotheses of the classification, it says that a nontrivial subgroup of odd order normal in the centralizer of an involution forces the ambient simple group to be a group of Lie type in odd characteristic or one of the alternating groups of certain degrees.

While formalizing the first-generation proof, we found counterexamples to a closure assertion used in a published route to UGT. This obstruction concerns that particular argument. UGT also has other proofs. Here we explain the obstruction and develop an alternative argument for the simple-group case using Solomon's 1976 theory of maximal $2$-components, which provides a framework for comparing the simple pieces arising in different involution centralizers.
\end{abstract}
\maketitle

\section{Overview}

The classification of finite simple groups (CFSG) is a monumental achievement in the history of mathematics. A group is
\dfn{simple} if it is nontrivial and has no normal subgroups other than
itself and the identity subgroup. Every finite group can be broken into
simple factors by a composition series. Indeed, the Jordan--H\"older theorem
says that the resulting factors, counted with multiplicity, do not
depend on the series. Classifying these factors does not tell us every
way to assemble a finite group, but it tells us which building blocks
are available.
The CFSG catalogs every finite simple group:

\begin{theorem*}
[Classification of finite simple groups]
Every finite simple group is either cyclic of prime order, an alternating group $A_n$ for $n\ge5$, a simple group of Lie type, or one of the twenty-six sporadic groups, named after their discoverers apart from the Baby Monster and the Monster.
\end{theorem*}

The proof grew into a collective enterprise spanning much of the
twentieth century. Richard Brauer made centralizers of elements of
order two central to the recognition of simple groups. Walter Feit
and John Thompson's odd-order theorem, published in 1963, showed that
every nonabelian finite simple group has such an element
\cite{FeitThompson}. Michio Suzuki and Thompson made powerful tools for recovering a group from its subgroups, while Daniel
Gorenstein gave the effort a guiding program and an
organizing framework. Michael Aschbacher, Richard Lyons, Ronald Solomon,
and many others supplied the structural and recognition theorems that
carried that program forward. Solomon's historical account
\cite{SolomonHistory} describes both the ideas and the extraordinary
collaboration behind them.

What is now referred to as the \emph{first-generation proof} is made up of an extensive web of papers, whose main framework was already established by the early 1980s. Gorenstein's 1983 volume \cite{Gorenstein} records
much of the relevant work.
Work toward completion and
verification continued. For example,  the substantial remaining case of quasithin groups was
resolved by Aschbacher and Stephen Smith in work published in 2004.
Aschbacher's account \cite{AschbacherStatus} explains the distinction
between the early announcements and the work needed to secure the
proof.
Beginning in the early 1980s, Gorenstein, Lyons, and Solomon also undertook a second-generation project, seeking to reorganize and simplify large parts of the proof into a systematic series of volumes. These efforts reflect the scale
of the achievement.

CFSG should be thought of as a problem of identification.
 Suppose
there were a finite simple group of smallest order missing from the
``known list''. All the simple groups arising as sections of its proper subgroups
would already be known. One then examines those subgroups, compares
the information they provide, and proves that the supposedly new group
must itself be one of the known groups. To this end, group theorists have made great use of
centralizers of involutions: the subgroups consisting of all elements
that commute with a given element of order two. Such centralizers are
proper subgroups of a nonabelian simple group, but their structure can
constrain the whole group.

The Unbalanced Group Theorem (UGT) is one of the key results that makes
this ``local-to-global'' strategy work. Roughly speaking, if even one
involution centralizer has a nontrivial normal subgroup of odd order,
then the ambient simple group belongs to particular familiar families.

To make this precise, we recall some definitions. Throughout, all groups in this paper are finite. Let $G$ be a group. An \dfn{involution} is an
element of order two. The \dfn{centralizer} of a subset $A$ of $G$ is
\[
 C_G(A)=\{g\in G:ga=ag\text{ for every }a\in A\}.
\]
We denote this centralizer by $C_G(t)$ when $A=\{t\}$. The \dfn{odd core} $O(G)=O_{2'}(G)$
is the largest normal subgroup of $G$ of odd order. It exists because
the product of two normal subgroups of odd order is again a normal
subgroup of odd order. The subscript $2'$ means ``prime to two.''

Normality depends on the ambient group. In particular, a subgroup can be normal in
$C_G(t)$ without being normal in $G$. Although a nonabelian simple group $G$ has no nontrivial normal subgroup of odd
order, an involution centralizer $C_G(t)$ may have one. The unbalanced-group problem asks what this tells us about $G$.

\begin{problem}[Unbalanced-group problem: simple-group case]
Which nonabelian finite simple groups $G$ contain an involution $t$
for which
$O(C_G(t))\ne 1$?
\end{problem}

Such a simple group is called {\it unbalanced}. Generally, a finite
group $G$ is unbalanced if $O(C_G(t))\nleq O(G)$ for some
involution $t\in G$. For a nonabelian simple group $G$, the Feit--Thompson theorem \cite{FeitThompson} implies $G$ has even order and hence $O(G)=1$,
so the two conditions agree.

The Unbalanced Group Theorem answers this question under the
inductive hypothesis used in the classification program, which
we now make precise.
A \dfn{section} of a group $X$ is a quotient $A/N$, where $A\le X$ and
$N\unlhd A$. Let $\K$ be the catalog of {\it known nonabelian finite
simple groups}. Namely, they are the alternating groups, the simple groups of Lie type,
and the twenty-six sporadic groups. A \dfn{$\K$-group} is a group
whose nonabelian simple sections belong to this catalog. A group is
\dfn{$\K$-proper} if every proper subgroup is a $\K$-group.
This condition is natural in a classification proof. If $G$ is a
nonabelian simple group of least order outside the catalog, every
nonabelian simple section of a proper subgroup has smaller order.
Consequently $G$ is $\K$-proper.

Groups of Lie type are the finite groups constructed from algebraic
groups over finite fields, together with their twisted analogs.
The groups $\PSL_n(q)$ are examples; they are  the determinant-one
matrices over the finite field of $q$ elements modulo the scalar
matrices. Similarly, $\PGL_n(q)$ is the group of all invertible matrices
modulo the nonzero scalar matrices. We say that a simple group is of \dfn{odd Lie type} if it
is isomorphic to a simple group of Lie type in odd characteristic.
There are small coincidences such
as $A_5\cong\PSL_2(5).$
We now state the simple-group case of the Unbalanced Group Theorem.

\begin{theorem}[UGT]
\label{thm:UGT}
Let $G$ be a nonabelian simple $\K$-proper group. If
$O(C_G(t))\ne1$ for some involution $t\in G$, then either
$G$ is of odd Lie type, or  $G\cong A_{4a+3}$
for some positive integer $a$.
\end{theorem}

\begin{remark}
The version of UGT stated above has been formalized in Lean
in the Axiom Math CFSG repository. Our project website provides
a link to the formal proof.
\end{remark}

\cref{thm:UGT} gives an important reduction in the
classification program. Suppose that $G$ were a nonabelian simple
group of smallest order outside the known catalog. Its proper
subgroups satisfy the required inductive hypothesis. If
$O(C_G(t))\ne1$ for some involution $t$, the theorem would identify
$G$ with a group in the catalog, a contradiction. Therefore, any such
counterexample must satisfy
\[
O(C_G(t))=1
\qquad\text{for every involution }t\in G.
\]
UGT therefore removes all unbalanced groups from the remaining
classification problem.

The theorem also has an important connection with the
\dfn{$B$-theorem}. Roughly speaking, the $B$-theorem ensures that
the simple pieces visible after removing the odd core of an
involution centralizer can be realized by suitable subgroups of
the centralizer itself. More precisely, when $O(G)=1$, every
quasisimple component of $C_G(t)/O(C_G(t))$ is the image of a
quasisimple component of $C_G(t)$. We define components in
\cref{sec:preliminaries}. This lifting property allows one to
study actual subgroups of $G$, compare them across different
centralizers, and apply recognition theorems to identify $G$.

For a smallest counterexample to CFSG, the displayed consequence
of UGT makes this lifting property immediate. Namely, there is no odd
core to remove. The corresponding $B$-property for its proper
subgroups and their sections follows from independently
established results for $\K$-groups. Therefore, the simple-group form
of UGT supplies the ambient reduction needed here without
requiring an independent proof of the unrestricted $B$-theorem
as an additional input. For the historical relationship between
the two theorems, see \cite[\S1]{GilmanSolomon},
\cite[Chapter 3]{Gorenstein}, and
\cite[\S\S1.7--1.8]{ALSS}.

The restriction to involutions in $G$ distinguishes our statement
from some other formulations of UGT.

\begin{remark}
More general versions of UGT treat involutions acting from
outside a simple normal subgroup.
\cref{thm:UGT} is the simple-group form required for the
classification induction.
\end{remark}

For alternating groups, three fixed points of an involution account
for the nontrivial odd core.

\begin{example}
As noted above, the groups $A_{4a+3}$, for $a\ge1$, are unbalanced.
Indeed, for $A_7$, let
\[
t=(12)(34), \qquad U=\langle(567)\rangle.
\]
The involution $t$ fixes precisely the three points $5,6,7$.
Every element of $C_{A_7}(t)$ permutes these fixed points, so
conjugation preserves $U$, the alternating group on those three
points. Therefore, $U$ is normal in $C_{A_7}(t)$ with order
three, and consequently
\[
1\ne U\le O(C_{A_7}(t)).
\]
Hence $A_7$ is unbalanced, even though simplicity prevents $U$
from being normal in $A_7$ itself.

The same argument works in $A_{4a+3}$. Take an involution $t$
consisting of $2a$ disjoint transpositions and fixing the remaining
three points. The even number of transpositions ensures that
$t\in A_{4a+3}$. The subgroup of order three generated by a
$3$-cycle on the fixed points is normal in $C_{A_{4a+3}}(t)$,
so this centralizer has nontrivial odd core.
\end{example}

\subsection{An obstruction to an accepted route to UGT}
\label{sec:original}
Our work on formalizing CFSG requires making the hypotheses and
dependencies of its many theorems explicit. In this
effort, we have assembled a comprehensive errata list. Most of the
errors are straightforward to correct: typographical
errors, omitted hypotheses, and similar local issues. The difficulty
considered here requires a change to an argument.

The first-generation proof of UGT is not contained in a single paper.
Gilman--Solomon's Theorem~A \cite[p.~59]{GilmanSolomon} proves the
Unbalanced Group Conjecture for a group whose proper sections satisfy it,
subject to Hypothesis~S \cite[p.~58]{GilmanSolomon}, a list of
standard-component problems, each asking that a group with a standard
component of a specified type be identified. These problems were settled
in separate papers over the following years, with the $\mathrm{PSL}_3(4)$ case
completed by Cheng and Held in 1985 \cite[pp.~147--148]{ChengHeld1985}.
No single reference, as far as we know, records the point at which Hypothesis~S was fully
settled. Gorenstein's 1983 volume \cite{Gorenstein} develops the
unbalanced-group argument; the historical overview in
\cite[pp.~40--41]{GLS1} describes the collective work on the related
$B_2$-property. The pattern, a result announced
modulo components completed later, is discussed in \cite{AschbacherStatus}.
Walter's 1986 memoir \cite{Walter} gives a treatment organized around
the signalizer functor method,
and is recognized by Aschbacher
\cite[\S4, p.~10]{Aschbacher2013} as a route to UGT and the $B$-conjecture. It is the
treatment examined here.

Unexpectedly,
our formalization found explicit counterexamples to a closure assertion in Walter's
proof of UGT  \cite{Walter}, leaving a key
step of that argument unjustified.  We explain the obstruction
and develop an alternative argument for the simple-group case using
Solomon's 1976 theory of maximal $2$-components.

\begin{remark}[Other routes to UGT]
\label{rem:other-routes}
This difficulty does not obstruct CFSG. In particular, we have
Gorenstein's account following an
argument of Morton Harris \cite[\S4.5, p.~291]{Gorenstein}.
There is also a proof of UGT through the second-generation work of
Gorenstein, Lyons, and Solomon (GLS). Under the inductive hypothesis of \cref{thm:UGT},
the nontrivial odd-order normal subgroup places the simple group
in GLS's odd-type case. Their classification of that case
\cite[Part III, Chapter 12, Theorem 1.17]{GLS8} identifies it as
a known group. Namely, the known-group analysis
\cite[Theorem 7.7.1]{GLS3}, with these corrections
\cite{GLSErrata}, then gives the required UGT family restriction.
This is a short deduction from substantial second-generation input,
not a repair of the obstruction described below.
A shorter deduction from the reductions used in this paper is
recorded in \cref{rem:shorter-formalized-route}.
\end{remark}

We outline the proof route where the difficulty arises.
The starting point is a nonabelian simple $\K$-proper group $G$
with an involution $t$ such that $O(C_G(t))\ne1$. The goal is
to show that $G$ is in one of the families in
\cref{thm:UGT}. The reductions either identify
$G$ with one of the required groups or lead to a configuration
involving two commuting involutions and a $2$-component of one
of their centralizers. A $2$-component is a perfect subnormal
subgroup whose quotient by its odd core is quasisimple; after
further quotienting by the center, one obtains a nonabelian
simple group (see
\cref{sec:preliminaries}).

The task is to find a $2$-component whose structure and
position in $G$ allow a recognition theorem to identify $G$.
To do this, the proof compares $2$-components in different
involution centralizers and selects one that is maximal with
respect to these comparisons. Results of Thompson--Burgoyne
and Aschbacher, together with the alternating-group analyses,
handle many of the possibilities. The remaining cases require
the work of Foote, Gilman--Solomon, Griess--Solomon, and Harris
\cite{Burgoyne,Aschbacher1977,Foote,GilmanSolomon,
GriessSolomon,Harris,ALSS}.

The difficulty arises in the comparison stage. The argument works with components whose
associated simple quotients belong to a specified family.
A later step requires a quotient obtained by taking an
involution centralizer to remain in that family. The closure
assertion used to justify this can fail. Namely, an involutory
automorphism can have a centralizer with a component whose
simple quotient lies outside the chosen family. Therefore,
the inference placing the resulting component back in the
family is unjustified.

This assertion is in John Walter's 1986 memoir
\cite{Walter}, in the preparation for Part~II,
Proposition~5.9(ii). The proposition appears on p.~145, with
its proof on pp.~145--148. The passage on p.~136 following
(5.2) introduces the family $\mathfrak L_0$ consisting of the groups $\PSL_2(q)$ for odd prime powers $q$ other than $9$, Fermat primes, and Mersenne primes.
A Fermat prime has the form $2^{2^n}+1$ for an integer $n\geq0$, and a Mersenne prime
has the form $2^n-1$ for an integer $n\geq2$.

The obstruction comes from field involutions,  automorphisms
induced by the order-two automorphism of a quadratic extension
of finite fields. For $\PSL_2(r^2)$, this automorphism raises
each matrix entry to its $r$th power. The following proposition
shows how a group in $\mathfrak L_0$ can have a field-involution
centralizer whose component lies outside $\mathfrak L_0$.

\begin{proposition}[Field-involution centralizers]
\label{prop:field}
Let $r\ge5$ be an odd prime power and let $\sigma$ be the automorphism
of $S=\PSL_2(r^2)$ induced by $x\mapsto x^r$ on matrix entries.
Then we have
\[
 C_S(\sigma)\cong\PGL_2(r),\qquad
 E(C_S(\sigma))=\Ltwo(C_S(\sigma))\cong\PSL_2(r).
\]
Here $E$ and $\Ltwo$ denote the ordinary and $2$-layers, defined in
\cref{sec:preliminaries}.
\end{proposition}

\begin{proof}
Put $k=\mathbf F_r$ and $F=\mathbf F_{r^2}$, the fields with $r$
and $r^2$ elements. A projective matrix
$[A]\in\PGL_2(F)$ is fixed by $\sigma$ precisely when
$A^\sigma=\lambda A$ for a scalar $\lambda$. Divide $A$ by any
nonzero entry $a$. Since $a^r=\lambda a$, the matrix $A/a$ is fixed
entrywise, and has entries in $k$. Hence
$C_{\PGL_2(F)}(\sigma)=\PGL_2(k)$.

Every element of $k^\times$ is a square in $F^\times$. For example,
if $g$ generates $F^\times$, then $k^\times=\langle g^{r+1}\rangle$,
and $r+1$ is even. Therefore, every projective matrix over $k$ has square
determinant over $F$, and the entire fixed group lies in $\PSL_2(F)$.
This proves the centralizer assertion.

The subgroup $\PSL_2(r)$ is nonabelian simple, perfect, and normal
of index two in $\PGL_2(r)$. Any odd normal subgroup of the latter
maps trivially to this quotient of order two, hence lies in
$\PSL_2(r)$ and is trivial. The derived subgroup is $\PSL_2(r)$,
so this is its unique component and its unique $2$-component.
\end{proof}

\cref{prop:field} shows why the proposed closure
fails. Start with $S=\PSL_2(49)$, which belongs to $\mathfrak L_0$.
The number $49$ is an odd prime power, is not $9$, and is not a prime.
The field involution fixes a subgroup isomorphic to $\PGL_2(7)$.
The simple component of that subgroup is $\PSL_2(7)$, which does
\emph{not} belong to $\mathfrak L_0$, because $7$ is a Mersenne prime.
Therefore, taking the component of an involution centralizer can carry us
outside the chosen family. The same calculation gives the following
three examples; the middle column records the simple component of
the field-involution centralizer.
\medskip

\begin{center}
\begin{tabular}{|lll|}
\toprule
Group in $\mathfrak L_0$ & Centralizer component & Reason it is excluded\\
\midrule
$\PSL_2(49)$ & $\PSL_2(7)$ & $7$ is a Mersenne prime\\
$\PSL_2(81)$ & $\PSL_2(9)$ & $9$ is excluded explicitly\\
$\PSL_2(289)$ & $\PSL_2(17)$ & $17$ is a Fermat prime\\
\bottomrule
\end{tabular}
\end{center}

\medskip \noindent
Here the involution is an automorphism of $S$. It can be realized
as an element of the larger group $S\rtimes\langle\sigma\rangle$;
it is not an involution belonging to $S$ itself.

We explain where the closure assertion enters Walter's proof.
The argument compares components in different involution centralizers
and needs to show that a newly encountered component still belongs
to a specified family. The \dfn{type} of a
component is the isomorphism type of its nonabelian simple quotient,
after removing its odd core and center. Knowing that two components
have the same type transfers membership in a family only if one
already knows that this common type belongs to that family.

On p.~146 of \cite{Walter}, the relevant family is denoted by
$\mathscr M_2$ and consists of components of $\mathfrak L_0$-type.
Starting from a component $L_t$, Walter forms
\[
 L_{t,s}=L(C_{L_t}(s)),
\]
the layer of the centralizer of the involution $s$ in $L_t$, using
his notation for the layer. In the branch $M_s^t\ne M_s$, that is,
when conjugation by $t$ sends $M_s$ to a different component, the
proof identifies the type of $M_s$ with that of $L_{t,s}$ and uses
this identification to place $M_s$ in $\mathscr M_2$.

The missing justification is the assertion that the type of
$L_{t,s}$ still belongs to $\mathfrak L_0$. Membership of the starting
type in $\mathfrak L_0$ does not establish this. Indeed, the calculation
above shows that taking an involution centralizer can produce an
excluded type. Equality of the types of $M_s$ and $L_{t,s}$ cannot
supply the missing membership. For instance, if the resulting type
is $\PSL_2(7)$, identifying another component with that type does
not put either one back in $\mathfrak L_0$. The subsequent argument
within $\mathscr M_2$ therefore requires an additional justification
or a different comparison argument.

The scope of these counterexamples deserves emphasis.

\begin{remark}
The examples above refute the closure assertion used in the proof
of Proposition~II.5.9(ii). They do not provide groups that violate its
conclusion. Namely, we have identified a gap
in this inference, not a counterexample to the proposition
itself or to UGT.
\end{remark}

Here we give an alternative argument. Rather than
assuming that the list $\mathfrak L_0$ survives every comparison,
it keeps track of the actual components and the involutions used
to compare them. Under suitable maximality and rank hypotheses,
we prove that the relevant comparisons preserve the simple
quotient. The precise statement is \cref{thm:P1} below,
which is the main theorem of this paper.
Solomon's theory of maximal $2$-components \cite{Solomon} supplies
the method for this comparison argument. The maximality reductions
come from Gilman--Solomon \cite{GilmanSolomon}, and the final
recognition uses the work of Foote and Harris as described in
\cref{sec:proof}. We develop these arguments with the witnessing
involutions and the passages through odd-core quotients made explicit.

Our description of the approach as first-generation refers to this
component-comparison and recognition strategy. For a systematic
exposition of component calculus and known-group calculations, we
also cite the later volumes of Gorenstein, Lyons, and Solomon
\cite{GLS2,GLS3}. The date of an exposition should be distinguished
from the provenance of the results it presents. Our GLS citations
identify the precise statements used below; they do not constitute
an appeal to the separate second-generation odd-type classification
route described in \cref{rem:other-routes}.

\cref{thm:P1} is proved in Sections~3--8, and we apply it to UGT in
\cref{sec:proof}.
Under its maximality and rank hypotheses, that theorem shows that
the allowed comparisons preserve the simple top. In \cref{sec:proof},
we combine this control with the reductions of Gilman--Solomon and
the recognition theorems of Foote and Harris to deduce the
simple-group case of UGT. This is the route formalized by AxiomProver.

The same reductions also yield a shorter deduction of UGT, since the
GS-maximality they establish already satisfies Foote's hypothesis;
see \cref{rem:shorter-formalized-route}.
On the other hand, \cref{thm:P1} is also stronger than what is needed for UGT
and we believe it to be of independent interest.
Thus we choose to structure this paper around
the proof of the full \cref{thm:P1}.

\section{Preliminaries}
\label{sec:preliminaries}

The comparison argument uses components, their simple quotients, and
the involutions through which they are compared. We introduce these
notions, state the comparison theorem, and collect its basic inputs.
Throughout, all groups are finite. A group of order a power of two is a \dfn{$2$-group}. We write $S_n$ and $A_n$ for the symmetric and alternating groups on $\{1,\ldots,n\}$, respectively. We use $O(X)$ for the largest normal subgroup of $X$ of odd order, and $O_2(X)$ for its largest normal $2$-subgroup, called its \dfn{$2$-core}. The trivial group and its identity element are both denoted by $1$. For subgroups $A,B\leq X$, we have the commutator subgroup
\[[A,B]=\langle a^{-1}b^{-1}ab:a\in A,\ b\in B\rangle.\]
For an element $b$, write $[A,b]=\langle a^{-1}b^{-1}ab:a\in A\rangle$. Write $X'=[X,X]$, and define the derived series by $X^{(0)}=X$ and $X^{(i+1)}=(X^{(i)})'$. Its eventual constant term is the \dfn{perfect residual} $X^{(\infty)}$. A group $X$ is \dfn{perfect} if $X'=X$ and \dfn{solvable} if $X^{(\infty)}=1$. Every perfect subgroup of $X$ is contained in $X^{(\infty)}$.

A subgroup $J$ is \dfn{subnormal} in $X$ if there is a chain $J=J_0\unlhd J_1\unlhd\cdots\unlhd J_n=X$. We write $Z(X)$ for the center of $X$. A group $J$ is \dfn{quasisimple} if it is perfect and $J/Z(J)$ is nonabelian simple. A \dfn{covering group} of a nonabelian simple group $T$ is a quasisimple group $Q$ with $Q/Z(Q)\cong T$. It is a \dfn{perfect double cover} if $|Z(Q)|=2$. An \dfn{ordinary component} of $X$ is a subnormal quasisimple subgroup. Distinct ordinary components commute; their product is the \dfn{layer} $E(X)$. A group that is a product of commuting quasisimple subgroups is \dfn{semisimple}. Such a product is a central product: each factor meets the product of the others in its center.

A \dfn{$2$-component} of $X$ is a perfect subnormal subgroup $J$ for which $J/O(J)$ is quasisimple. A \dfn{local $2$-component} of $G$ is a $2$-component of $C_G(a)$ for some involution $a$. When distinguishing these from components of $G$ itself, we call the latter \dfn{global components}. The product of the $2$-components of $X$ is the \dfn{$2$-layer} $\Ltwo(X)$. Each $2$-component is normal in the $2$-layer. Distinct $2$-components commute modulo $O(X)$, although they need not commute in $X$. Define
\[Z^*(X)/O(X)=Z(X/O(X))\quad\text{and}\quad\tau(X)=X/Z^*(X).\]
Thus, $Z^*(X)$ is the inverse image of $Z(X/O(X))$. If $J$ is a $2$-component, then $\tau(J)$ is nonabelian simple. We call $\tau(J)$ its \dfn{simple top}, and the isomorphism class of $\tau(J)$ its \dfn{type}. For a group $Q$, a group $M$ is \dfn{odd-by-$Q$} if $M/O(M)\cong Q$.

The group $O^{2'}(X)$ is the smallest normal subgroup of $X$ with odd-order quotient. Equivalently, it is generated by the elements of $X$ whose orders are powers of two. Such elements are called \dfn{$2$-elements}. The symbols $O^{2'}(X)$ and $O_{2'}(X)=O(X)$ have different meanings.

An \dfn{elementary abelian $2$-group} has the form $C_2^d$;
the \dfn{$2$-rank} $m_2(X)$ is the largest rank of such
a subgroup of $X$. A \dfn{fourgroup} is a group isomorphic to $C_2^2$, and a \dfn{line} in an elementary abelian $2$-group is a subgroup of order two. We write $\Inv(X)$ for the set of involutions of $X$ and $U^\#=U\setminus\{1\}$. For an abelian $2$-group $P$, let $\Omega_1(P)=\{x\in P:x^2=1\}$. We write $\Syl_2(X)$ for the set of Sylow $2$-subgroups of $X$
and $|X|_2$ for the largest power of two dividing $|X|$.

For subsets $A,B\subseteq X$, write $C_X(A,B)=C_X(A)\cap C_X(B)$, allowing either argument to be a single element. Conjugation is written $x^g=g^{-1}xg$ and $M^g=g^{-1}Mg$. We write $N_X(M)$ for the normalizer of $M$ in $X$.
A \dfn{$2$-local subgroup} of $X$ is $N_X(Q)$
for a nontrivial $2$-subgroup $Q\leq X$. For subgroups $A,B$, the notation $\langle A^B\rangle$ denotes the group generated by $A^b$ for $b\in B$. In particular, $\langle A^X\rangle$ is the normal closure of $A$ in $X$ when $A\leq X$.

For $M\leq X$, put
\[\CC_X(M)=\{g\in N_X(M):[M,g]\leq O(M)\}.\]
This is the kernel of the action of $N_X(M)$ on $M/O(M)$. For a perfect group $M$ such that $M/O(M)$ is quasisimple, and a $2$-subgroup $U\leq\CC_G(M)$, write
\[M_U=C_M(U)^{(\infty)}\quad\text{and}\quad M_u=M_{\langle u\rangle}.\]
We will repeatedly use that $M_UO(M)=M$; this is proved in \cref{lp:lem:fixed-layer}. We say that a subgroup $D\leq M$ \dfn{covers} $M/O(M)$ if $DO(M)=M$.

The symbols $\Aut(X)$ and $\operatorname{Inn}(X)$ denote the automorphism group and its subgroup of inner automorphisms, and $\Out(X)=\Aut(X)/\operatorname{Inn}(X)$. A finite group is \dfn{nilpotent} if it is the direct product of its Sylow subgroups. The \dfn{Fitting subgroup} $F(X)$ is the largest nilpotent normal subgroup of $X$. The \dfn{generalized Fitting subgroup} is $F^*(X)=F(X)E(X)$. We use the standard theorem
\[C_X(F^*(X))\leq F^*(X)\]
from \cite[Theorem~3.6]{GLS2}. In particular, if $O(X)=1$, then $F(X)=O_2(X)$. Finally, $O_{2',2}(X)$ is given by
\[O_{2',2}(X)/O(X)=O_2(X/O(X)).\]

\subsection{Comparison relations}

To compare the $2$-components arising in different involution
centralizers, we adapt the correspondence of Gilman--Solomon
(GS) \cite[p.~56]{GilmanSolomon} and the maximality framework of Foote
\cite{Foote}. Our GS relation uses a containment in place of Gilman--Solomon's
layer equality;
\cref{lp:lem:gs-criterion} explains the passage between these forms
where it is needed. The formulations below record the witnessing
involutions explicitly and distinguish the pointed and mirror steps
used in our argument.

\begin{definition}
\label{def:relations}
An \dfn{occurrence} is a pair $(a,J)$ in which $a$ is an involution
and $J$ is a $2$-component of $C_G(a)$. Suppose that $(a,J)$ and
$(b,K)$ are occurrences, $a$ and $b$ commute, and $b\in\CC_G(J)$.
A \dfn{GS correspondence}, with these witnesses, is the inclusion
\begin{equation}
 J_b\le\langle K,K^a\rangle.
 \label{eq:corr}
\end{equation}
It is \dfn{isomorphic} if $K^a=K$ and $J_bO(K)=K$.
The fixed-layer lemma identifies $J_b$ with $\Ltwo(C_J(b))$.

A \dfn{pointed Foote step} $(a,J)\longrightarrow_F(b,K)$ requires
the same hypotheses, $a\ne b$, and the equality
\begin{equation}
 \left\langle
 \left(O^{2'}(C_J(b)O(C_G(b)))\right)^{\Ltwo(C_G(b))}
 \right\rangle=\langle K,K^a\rangle.
 \label{eq:pointed}
\end{equation}
An occurrence is \dfn{pointed-maximal} if every finite chain of
pointed Foote steps starting there preserves the isomorphism type
of its simple top. The endpoint occurrence of each step must be the
starting occurrence of the next. A local $2$-component is
\dfn{GS-maximal} if every forward chain of GS correspondences
preserves its simple top, with the witnessing involutions allowed
to be chosen independently at successive steps.

A \dfn{mirror step} $J\longrightarrow_M K$ has commuting
involutions $z,s$, with $J$ a $2$-component of $C_G(z)$,
$J^s\ne J$, $K$ a $2$-component of $C_G(s)$, and a $2$-component
$D$ of $C_G(z)\cap C_G(s)$ satisfying
\[
 D\le\langle J,J^s\rangle,\qquad
 D\le\langle K,K^z\rangle.
\]
Write $J\rightsquigarrow K$ for a finite chain of GS
correspondences, mirror steps, and conjugations, allowing the
empty chain. A local $2$-component is \dfn{mirror-maximal} if
every continuation preserves its simple top.
\end{definition}

A subgroup of a direct product of groups is \dfn{diagonal} on a set of factors if it projects isomorphically onto each of those factors and trivially onto the others. For example, the automorphism exchanging the factors of $T\times T$ fixes the diagonal $\{(x,x):x\in T\}$, which is isomorphic to either factor but is neither. The \dfn{support} of a subgroup of a direct product is the set of factors on which it has nontrivial projection.

The small simple types remaining in the UGT reduction lead to the
following hypotheses. Their rank condition will be verified in
\cref{sec:proof}.

\begin{hypothesis}
\label{hyp:ambient}
The group $G$ is nonabelian simple and $\K$-proper. Fix a simple group $T$ isomorphic to $A_7$ or to $\PSL_2(q)$ for an odd prime power $q\geq5$, and put
\[
 \mathcal F_T=\{A\leq G:\tau(A)\cong T\text{ and }(z,A)\text{ is pointed-maximal for some }z\in\Inv(G)\}.
\]
Assume that every member of $\mathcal F_T$ has $2$-rank two.
\end{hypothesis}

For the comparison argument in the remainder of Sections~2--8,
we assume \cref{hyp:ambient}, with the following exceptions.
The fixed-layer lemma \cref{lp:lem:fixed-layer} holds under its own
stated hypotheses, and the known-group assertion in
\cref{lp:lem:local-b} requires only that $H$ be a $\K$-group.
The correspondence lemma \cref{lp:lem:gs-foote}, the rank-increase
lemma \cref{lp:lem:rank-increase}, and the maximality criterion
\cref{lp:lem:gs-criterion} do not require the assumption on
$\mathcal F_T$; we retain the assumption that the ambient $G$ is
nonabelian simple and $\K$-proper, together with the hypotheses
stated in each lemma. In particular, the rank-increase lemma requires
$m_2(J)\ge2$ for its source component, and the maximality criterion
requires the stated local $B$-property. These results are therefore
available in \cref{sec:proof} before the family-rank hypothesis is
established.

Under the full hypotheses of \cref{hyp:ambient}, pointed maximality
controls the larger collection of comparisons, including mirror steps.

\begin{theorem}[Preservation of simple tops]
\label{thm:P1}
\label{thm:main}
Assume \cref{hyp:ambient}. If $A\in\mathcal F_T$ and $A\rightsquigarrow J$, then
$\tau(J)\cong T$. In particular, every member of $\mathcal F_T$
is mirror-maximal.
\end{theorem}

We first show that every member of $\mathcal F_T$ can be reached from a GS-maximal component of type $T$. We then exclude a GS-maximal component of type $T$ that is interchanged with another component by a commuting involution. The latter argument uses a family of subgroups closed under isomorphic correspondences, a signalizer construction, and an embedding theorem.

\subsection{Component calculus}
\label{lp:sec:background}

The following facts govern passage to odd-core quotients and to
centralizers of $2$-subgroups.
We use the component calculus as presented by Gorenstein, Lyons,
and Solomon \cite[\S5]{GLS2}, together with the coprime-action
results in Gorenstein's \emph{Finite Groups}
\cite[Chapter~5]{GorensteinFinite}.  If $R=O(X)$, the quotient map gives a bijection between the $2$-components of $X$ and the ordinary components of $X/R$. The inverse image of a component has a unique $2$-component, namely its perfect residual. We call this subgroup its \dfn{canonical perfect lift}. A subnormal subgroup remains subnormal after intersection with another subgroup, and the image of a $2$-component under a surjective homomorphism with odd kernel is a $2$-component.

We also use \dfn{$L_{2'}$-balance}: if a $2$-group $U$ acts on $X$, then $\Ltwo(C_X(U))\leq\Ltwo(X)$. In its comparison form, if $a,b$ are commuting involutions and $J$ is a $2$-component of $C_G(a)$ with $b\in\CC_G(J)$, then there is a $2$-component $K$ of $C_G(b)$ such that $J_b\leq\langle K,K^a\rangle$. See \cite[Theorem~5.24]{GLS2} and \cite[p.~56]{GilmanSolomon}. Thus, the comparison relation in \cref{def:relations} always has a target for these witnesses.

An action of $U$ on $R$ is \dfn{coprime} if $|U|$ and $|R|$ are relatively prime. For such an action, we use $R=[R,U]C_R(U)$ and $[R,U,U]=[R,U]$. If $U$ is a fourgroup and $R$ has odd order, then
\[
R=\langle C_R(u):u\in U^\#\rangle.
\]
We use fixed-point lifting. Namely if a $2$-group $U$ acts on $X$ and preserves an odd-order normal subgroup $R$, then
\[C_X(U)R/R=C_{X/R}(U).\]
This follows from conjugacy of complements to $R$ in $R\rtimes U$ by the Schur--Zassenhaus theorem \cite{GorensteinFinite}.

By the odd-order theorem \cite{FeitThompson}, odd-order groups are solvable. Consequently, an odd-order perfect group is trivial. These facts also give a useful uniqueness statement: if $P\unlhd X$ is perfect and $X/P$ is solvable, then $X^{(\infty)}=P$.
If an automorphism $\alpha$ of a perfect group $P$ acts trivially on $P/Z(P)$, then it is the identity. Indeed, the map $x\mapsto x^{-1}x^\alpha$ is a homomorphism from $P$ to the abelian group $Z(P)$ and is therefore trivial. Also, if a $2$-group $U$ acts on a group $X$ of even order, then $C_X(U)$ has even order: every nontrivial $U$-orbit has even size.

We use the three-subgroups lemma in the following form. Write $[A,B,C]=[[A,B],C]$. If $R\unlhd\langle A,B,C\rangle$ and two of $[A,B,C]$, $[B,C,A]$, and $[C,A,B]$ are contained in $R$, then so is the third.
Fixed-point lifting supplies the perfect subgroups used in our
comparisons: they retain the full quotient by the odd core.

\begin{lemma}[Fixed layers]\label{lp:lem:fixed-layer}
Let $M$ be perfect with $M/O(M)$ quasisimple, and let a
$2$-group $U$ normalize $M$ and act trivially on $M/O(M)$. Then we have
\[
C_M(U)O(M)=M,\qquad
 M_U/O(M_U)\cong M/O(M),\qquad C_M(U)/M_U\text{ has odd order}.
\]
In particular $M_U=O^{2'}(C_M(U))$ and it is the unique
$2$-component of $C_M(U)$. If $M$ is a $2$-component of $C_G(a)$
and $u$ is an involution commuting with $a$ and in
$\CC_G(M)$, then $M_u$ is a $2$-component of
$C_G(a)\cap C_G(u)$.
\end{lemma}

\begin{proof}
Put $R=O(M)$ and $C=C_M(U)$. Fixed-point lifting gives $CR=M$.
Since $M/R$ is perfect, $M_UR=M$, and hence
\[
 M_U/(M_U\cap R)\cong M/R,\qquad C=M_U(C\cap R).
\]
The group $M/R$ has trivial odd core, so $O(M_U)=M_U\cap R$.
The quotient $C/M_U$ has odd order; conversely, the perfect group
$M_U$ has trivial image in $C/O^{2'}(C)$ by the odd-order theorem.
Thus, $M_U=O^{2'}(C)$, and the component correspondence gives
uniqueness. Finally, intersecting a subnormal chain for $M$ in
$C_G(a)$ with $C_G(u)$ makes $C_M(u)$, and hence $M_u$,
subnormal in $C_G(a)\cap C_G(u)$.
\end{proof}

We first record the covering-group facts independently of the
family-rank hypothesis. If $Q$ is perfect, $O(Q)=1$, and
$Q/Z(Q)\cong T$, where $T\cong A_7$ or $\PSL_2(q)$ for odd
$q\ge5$, then $Q$ is either $T$ or its perfect double cover.
In the latter case its Sylow $2$-subgroups have a unique involution,
so $m_2(Q)=1$; in the former case $m_2(Q)=2$.
The odd central factors in the covers of $A_6$ and $A_7$ are
excluded by $O(Q)=1$. These covering-group and Sylow-subgroup
calculations are recorded in \cite[Section~6.1]{GLS3}.
The next lemma uses the family-rank hypothesis to exclude the
double-cover possibility.

\begin{lemma}\label{lp:lem:small-cover}
If $A\in\mathcal F_T$, then $A/O(A)\cong T$. The same conclusion
holds for every GS-maximal local $2$-component of type $T$.
\end{lemma}

\begin{proof}
Quotienting by an odd-order normal subgroup preserves $2$-rank: the
inverse image of an elementary abelian $2$-subgroup has a Sylow
$2$-subgroup mapping isomorphically onto it. Apply the preceding
covering-group facts to $Q=A/O(A)$. The rank-two hypothesis in
\cref{hyp:ambient} excludes the double cover, so $A/O(A)\cong T$.
Every pointed step is a GS correspondence, directly from its
defining equality and \cref{lp:lem:fixed-layer}. Thus, a GS-maximal
component of top $T$ is pointed-maximal at every occurrence and
belongs to $\mathcal F_T$.
\end{proof}

The involutions and fourgroups of $T$ supply the configurations used
in the comparison and signalizer arguments.

\begin{lemma}\label{lem:small-top-facts}
The group $T$ has one conjugacy class of involutions, every involution belongs to a fourgroup, and every involution centralizer is solvable. Its outer automorphism group is solvable. If $V\leq T$ is a fourgroup, then $N_T(V)$ acts transitively on $V^\#$.
\end{lemma}

\begin{proof}
A dihedral group of order $2n$ is the group with generators $r,s$ and relations $r^n=s^2=1$ and $srs=r^{-1}$; these groups are solvable.
For $A_7$, the involutions are the double transpositions. They form one conjugacy class, and their centralizers are subgroups of the product of a group of order eight and $S_3$, hence are solvable. For $\PSL_2(q)$ with $q$ odd, the matrix description gives one involution class, dihedral Sylow $2$-subgroups, and dihedral involution centralizers. These Sylow subgroups have order at least four. The Sylow $2$-subgroups of $A_7$ are also dihedral of order eight, so every involution of either group belongs to a fourgroup. Finally, $\Out(A_7)$ has order two. Writing $q=p^f$ with $p$ prime, $\Out(\PSL_2(p^f))$ is a product of a cyclic group of order two and a cyclic group of order $f$.

It remains to verify the assertion about $V$. A fourgroup in $A_7$ has either one orbit of size four and three fixed points, or has three orbits of size two and one fixed point. In the first case the alternating group on the four points supplies an element inducing a $3$-cycle on $V^\#$. In the second case an even permutation cyclically permuting the three two-point orbits does so.

Now let $T=\PSL_2(q)$, and write $I$ for the identity matrix. The inverse image of $V$ in the group $\operatorname{SL}_2(q)$ of determinant-one matrices has generators $i,j$ satisfying $i^2=j^2=-I$ and $ij=-ji$. Put $k=ij$ and $w=(I+i+j+k)/2$. The displayed relations give $\det(w)=1$ and show that conjugation by $w$ cyclically permutes the projective images of $i,j,k$. Thus, the image of $w$ normalizes $V$ and acts transitively on $V^\#$.
\end{proof}

The inductive hypothesis supplies the following local $B$-property
inside proper subgroups. Its use does not require the $B$-property
for $G$.

\begin{lemma}[$B$-property for known groups]\label{lp:lem:local-b}
Every $\K$-group $H$ satisfies
\begin{equation}\label{eq:localB}
[\Ltwo(N_H(Q)),O(N_H(Q))]\leq O(H)
\end{equation}
for every nontrivial $2$-subgroup $Q\leq H$.
If $O(H)=1$, the $2$-components of its $2$-local subgroups are
ordinary. Consequently, every proper subgroup of the ambient $G$
satisfies \eqref{eq:localB}, and the proper-subgroup $B$ hypothesis in Gilman--Solomon's
Lemma~3.5 is available.
\end{lemma}

\begin{proof}
Suppose first that $O(H)=1$. The known-group fixed-point result
\cite[Lemma~5.28]{GLS2}, with its hypotheses supplied by
\cite[Theorem~7.1.9]{GLS3}, says that every $2$-component of
$C_H(Q)$ is quasisimple. Put $M=N_H(Q)$ and let $J$ be a
$2$-component of $M$. Modulo $O(M)$ its component image
centralizes the normal $2$-subgroup $QO(M)/O(M)$. Hence
\[
 [J,Q]\le O(M)\cap Q=1.
\]
Intersecting a subnormal chain with $C_H(Q)$ makes $J$ a
$2$-component of $C_H(Q)$, so the cited result makes $J$
quasisimple. It is therefore an ordinary component of $M$.
Ordinary components centralize the odd core of $M$,
so the commutator in \eqref{eq:localB} is trivial in this case.

For arbitrary $H$, quotient by $R=O(H)$. The map
\[
 N_H(Q)\longrightarrow N_{H/R}(QR/R)
\]
is onto with odd kernel. Indeed, an element normalizing $QR/R$
can be adjusted by an element of $R$ to normalize the Sylow
$2$-subgroup $Q$ of $QR$. The image of a $2$-component under this
odd-kernel map is a $2$-component, and the image of the odd core
is contained in the odd core of the image. The case with trivial odd core
gives \eqref{eq:localB}.

Finally every nontrivial $2$-local subgroup of a nonabelian simple group is
proper, so $\K$-properness supplies the hypotheses. The right-hand
side in \eqref{eq:localB} is $O(H)$; we have not asserted
the global B-property for the unknown group $G$.
\end{proof}

\section{Comparing Components}
\label{lp:sec:transport}

The maximality argument in this section adapts Gilman--Solomon's
rank-increase lemma and maximality criterion
\cite[Lemmas~3.4--3.5]{GilmanSolomon}. Our goal is to reach each
pointed-maximal component from a GS-maximal one. We first relate the
GS and pointed Foote correspondences with witnesses fixed, then use
mirror steps to reverse the comparisons needed for this choice.

\begin{lemma}\label{lp:lem:gs-foote}
A GS correspondence with distinct witnesses $a,b$ is a pointed Foote
step with the same witnesses. Conversely, every pointed Foote step is
a GS correspondence. A GS correspondence with $a=b$ has $J=K$.
\end{lemma}

\begin{proof}
Put $D=J_b$, $E=\Ltwo(C_G(b))$, $R=O(C_G(b))$, and
$W=\langle K,K^a\rangle$. The GS condition is $D\leq W$.
The group $D$ is a $2$-component of $C_G(a)\cap C_G(b)$, and
$C_J(b)/D$ has odd order. Modulo $R$, its image has noncentral
projection on a component represented by $W$. If $K^a\ne K$, then
$a$ fixes $D$ pointwise and interchanges the two factors, so both
projections are noncentral. Taking normal closures in the layer,
and then the unique $2$-component lifts, gives
$\langle D^E\rangle=W.$
In particular $C_J(b)$ normalizes $W$. The group $R$ also normalizes
every $2$-component of $C_G(b)$, hence normalizes $W$.
The quotient $C_J(b)RW/W$ has odd order, since both the image of
$C_J(b)/D$ and the normal image of $R$ have odd order. Consequently
\[
F=O^{2'}(C_J(b)R)\leq W.
\]
On the other hand $D\leq F$, because $D=O^{2'}(D)$. Thus,
$\langle F^E\rangle=W$, the required pointed equality.

The converse follows from $D\leq F$. If $a=b$, then $D=J$ and
$K^a=K$, so $J\leq K$; two $2$-components of the same group cannot
be properly nested.
\end{proof}

Equality of the simple quotients permits a return to the source,
using a mirror step when two target components are interchanged.

\begin{lemma}\label{lp:lem:reverse}
Suppose $(a,J)\longrightarrow_F(b,K)$ and
$J/O(J)\cong K/O(K)\cong T$. Then $K\rightsquigarrow J$.
If the correspondence is isomorphic, its reverse is also isomorphic.
\end{lemma}

\begin{proof}
Let $D=J_b$. If $K^a\ne K$, the common-centralizer component
$D$ supplies the reverse mirror step, with witnesses $(b,a)$:
\[
D\leq\langle K,K^a\rangle,\qquad
D\leq J=\langle J,J^b\rangle.
\]
If $K^a=K$, then $D\leq K$ and $D\cap O(K)\leq O(D)$.
Since $D/O(D)\cong T\cong K/O(K)$, comparison of orders gives
$DO(K)=K$ and $D\cap O(K)=O(D)$. Thus, $a$ acts trivially on
$K/O(K)$. Intersecting a subnormal chain for $D$ in the common
centralizer with $C_K(a)$ shows that $D$ is its unique $2$-component.
Therefore $K_a=D\leq J$, which is the reverse GS correspondence.
Moreover $DO(J)=J$, so this reverse correspondence is isomorphic.
\end{proof}

\subsection{Increasing the centralizer rank}

The maximal choices below rely on an increase in quotient order or
centralizer rank. Starting from a nonisomorphic correspondence, we
can obtain such an increase while keeping the source witness $a$
fixed, although the second witness may change. This adapts
\cite[Lemma~3.4, pp.~68--69]{GilmanSolomon}, using only
$\langle a,b\rangle\le S$.

\begin{lemma}[Rank increase]
\label{lp:lem:rank-increase}
Let $J$ be a $2$-component of $C_G(a)$ with $m_2(J)\ge2$.
Let
\[
S\in\Syl_2(C_G(a)\cap N_G(J)),\qquad
P=S\cap\CC_G(J),\qquad b\in\Inv(P).
\]
If a correspondence from $(a,J)$ at $b$ is not isomorphic,
there are $e\in\Inv(P)$ and a correspondent $K$ at $(a,e)$
with $C_S(b)\le C_S(e)$ such that either
\[
 |K/O(K)|>|J/O(J)|,
\]
or
\[
 |K/O(K)|=|J/O(J)|,\qquad
 m_2(C_G(e)\cap\CC_G(K))>
 m_2(C_G(a)\cap\CC_G(J)).
\]
\end{lemma}

\begin{proof}
Choose $e\in\Inv(P)$ admitting a nonisomorphic correspondent and
such that $Q=C_S(e)$ contains $C_S(b)$ and is maximal among these
centralizers. Write $K$ for a nonisomorphic correspondent at $e$.
The correspondence gives $|K/O(K)|\ge|J/O(J)|$; see
\cite[Lemma~2.1(iv)]{Foote}. If the inequality is strict, we
are done. Suppose equality holds, and put $T_0=J/O(J)$.
Then $K^a\ne K$: otherwise $J_e\le K$ and order comparison
makes the correspondence isomorphic.

Set $M=C_G(e)$ and use bars for images modulo $O(M)$. The two
components give
\[
\overline{\langle K,K^a\rangle}=\bar K\times\bar K^a,
\qquad \bar K\cong T_0.
\]
These assertions and the diagonal description of $\bar J_e$
follow from the equal-order case of the correspondence calculation
\cite[Lemma~3.4, proof]{GilmanSolomon}. To see why the product
is direct, a nontrivial common center would contain an involution
fixed by $a$ and hence in the kernel of the diagonal map.
This would make $J_e/O(J_e)$ a proper central quotient of
$K/O(K)$, contrary to equality of orders. Put $P_0=P\cap Q=C_P(e)$. This group centralizes
$J_e/O(J_e)$, and therefore its permutation action on the two
factors has kernel
\[
R=C_{P_0}(\bar K\times\bar K^a),\qquad
P_0=\langle a\rangle\times R.
\]
Here $a$ is central in $S$, and the assertion about the kernel follows
because an automorphism fixing both factors and the diagonal pointwise
fixes both factors pointwise. The opposite factor $\bar K^a$ and
$\bar R$ centralize $\bar K$ and intersect trivially: $a$
centralizes $\bar R$ and interchanges the two direct factors. Lifting
$2$-subgroups through the odd kernel gives
\[
m_2(C_G(e)\cap\CC_G(K))
 \geq 2+m_2(R)>m_2(P_0).
\]
Thus, it suffices to show $m_2(P_0)=m_2(P)$.

Suppose otherwise. Since $P\trianglelefteq S$, the product $PQ$
is a $2$-group, and $P_0<P$ implies $Q<PQ$. Every proper subgroup of a finite $2$-group is properly contained in its normalizer. Applying this fact gives
\[
N_{PQ}(Q)>Q,\qquad N_{PQ}(Q)=N_P(Q)Q.
\]
Consequently $N_P(Q)>P_0$, and $P_0\trianglelefteq N_P(Q)$.
Choose $w\in N_P(Q)\setminus P_0$ whose image in
$N_P(Q)/P_0$ is an involution. Then $w\notin Q$ and
$w^2\in P_0$.

We have $|P_0|\geq4$, since $a,e$ are distinct commuting
involutions. If $|P_0|=4$, use the elementary fact from \cite[Lemma~3.4]{GilmanSolomon}: a finite $2$-group with an involution whose centralizer has order four has $2$-rank at most two. This contradicts
$m_2(P_0)<m_2(P)$. Thus, $|P_0|\geq8$.
Both $R$ and $R^w$ have index two in $P_0$, so their intersection
is nontrivial. Also $R\trianglelefteq Q$: the group $Q$ normalizes
$J_e$, hence its normal closure $\langle K,K^a\rangle$ in
$\Ltwo(M)$, and therefore the kernel of its action on the quotient in $P_0$.
Since $w^2\in P_0$, we also have
$R\cap R^w\trianglelefteq\langle Q,w\rangle$.
Choose an involution
\[
z\in(R\cap R^w)\cap Z(\langle Q,w\rangle).
\]
Then $C_S(z)$ properly contains $Q$. By maximality of $Q$, every
correspondence from $(a,J)$ at $z$ is isomorphic; let $V$ be its
single target.

Put $J_0=J_{\langle e,z\rangle}$. Since $z$ acts trivially on
both factors modulo their odd cores, fixed-point lifting shows that
$C_{\langle K,K^a\rangle}(z)^{(\infty)}$ still has quotient
$T_0\times T_0$. It is the
product of $K_z$ and $(K^a)_z$, $2$-components of
$C_G(e)\cap C_G(z)$ by \cref{lp:lem:fixed-layer}.
The group $J_0$ projects diagonally onto both factors, so its normal
closure in that fixed layer is the whole fixed layer. By $L_{2\prime}$-balance
this fixed layer lies in $\Ltwo(C_G(z))$. But $J_0\leq J_z$, and
the normal closure of $J_z$ in $\Ltwo(C_G(z))$ is the single
component $V$. This would place an odd-by-$(T_0\times T_0)$ group
inside $V$, although $V/O(V)\cong T_0$, an impossibility.
Hence $m_2(P_0)=m_2(P)$. Finally $P$ is a Sylow $2$-subgroup of
$C_G(a)\cap\CC_G(J)$, giving the stated strict rank increase.
\end{proof}

\subsection{Choosing a GS-maximal component}

To obtain GS-maximality, it suffices to check correspondences at
involutions in a chosen Sylow subgroup and a Sylow condition at
their targets. The rank increase will make this criterion applicable.

\begin{lemma}[A criterion for GS-maximality]
\label{lp:lem:gs-criterion}
Assume the proper-subgroup $B$-property of \cref{lp:lem:local-b}.
Let $a$ be an involution, let $J$ be a $2$-component of $C_G(a)$, let
$S\in\Syl_2(C_G(a)\cap N_G(J))$, and put
$P=S\cap\CC_G(J)$. Suppose every correspondence from $(a,J)$
at an involution $b\in P$ is isomorphic. Suppose also that, for
$b\in\Inv(C_P(S))$ and its target $K$,
\[
 S\in\Syl_2(C_G(b)\cap N_G(K)).
\]
Then every edge of every forward chain of GS correspondences beginning at $J$
is isomorphic. In particular $J$ is GS-maximal.
\end{lemma}

\begin{proof}
The proof of \cite[Lemma~3.5, pp.~69--70]{GilmanSolomon} gives
the assertion for their stronger correspondence
\[
 J_b=\Ltwo(C_{\langle K,K^a\rangle}(a)).
\]
Our assumptions imply theirs, including the proper-subgroup
$B$-property used in their Lemma~3.3.

Suppose $X$ is reached from $J$ by such isomorphic correspondences,
and consider one of our correspondences from $(c,X)$ to $(d,M)$.
Balance supplies a stronger correspondence to $(d,N)$, which is
isomorphic by the cited result. Thus,
$X_dO(N)=N=N^c$, whereas $X_d\leq\langle M,M^c\rangle$.
Modulo $O(C_G(d))$, the image of $X_d$ is the component represented
by $N$. Since it lies in the product of the components represented
by $M$ and $M^c$, we have $N=M$ or $N=M^c$. The equality $N^c=N$
forces $M=N$ in either case. Induction on the chain length now
proves the assertion for our relation.
\end{proof}

Maximizing centralizer rank and then Sylow order supplies a
GS-maximal predecessor for each member of $\mathcal F_T$.

\begin{lemma}[GS-maximal predecessors]
\label{lp:lem:optimized}
For each $A\in\mathcal F_T$, there is a GS-maximal $2$-component $Y$ of
type $T$ with $Y\rightsquigarrow A$.
\end{lemma}

\begin{proof}
Choose a pointed-maximal occurrence $(z,A)$. Let $\mathcal R$ be
its finite closure under pointed Foote steps and simultaneous
conjugations of both entries. Each pair in $\mathcal R$ remains
pointed-maximal of type $T$, hence has its component in $\mathcal F_T$.
The rank hypothesis and \cref{lp:lem:small-cover} give
$J/O(J)\cong T$ for every $(a,J)\in\mathcal R$.
\cref{lp:lem:reverse}, together with inverse conjugations, gives
$J\rightsquigarrow A$ for all these pairs.

Choose $(a,Y)\in\mathcal R$ maximizing lexicographically
\[
\rho(a,Y)=m_2(C_G(a)\cap\CC_G(Y)),\qquad
\nu(a,Y)=|C_G(a)\cap N_G(Y)|_2.
\]
Let $S\in\Syl_2(C_G(a)\cap N_G(Y))$ and
$P=S\cap\CC_G(Y)$. Any GS target with this fixed source
occurrence either has the same source and target or belongs to $\mathcal R$ by
\cref{lp:lem:gs-foote}. \cref{lp:lem:rank-increase} and
maximality of $\rho$ therefore make every correspondence at
$b\in\Inv(P)$ isomorphic.

If $b\in\Inv(C_P(S))$, then $b\in Z(S)$. The group $S$
normalizes $Y_b$ and its unique containing component $K$, so
$S\leq C_G(b)\cap N_G(K)$. Also $P$ acts trivially on
$Y_b/O(Y_b)$, which covers $K/O(K)$. Hence
$\rho(b,K)\geq\rho(a,Y)$. The pair $(b,K)$ belongs to
$\mathcal R$, unless it is the original pair.
The first maximum forces equality of ranks, and the second forces
$S\in\Syl_2(C_G(b)\cap N_G(K))$. \cref{lp:lem:gs-criterion}
proves the result.
\end{proof}

\subsection{A family closed under isomorphic correspondences}
\label{lp:sec:IT}

Suppose a commuting involution interchanges two components, one
of which is GS-maximal. For the contradiction argument, we need a
conjugacy-invariant family containing this pair and closed under
isomorphic correspondences.

\begin{proposition}\label{lp:prop:IT}
Suppose some GS-maximal $2$-component of type $T$ has a distinct
conjugate under an involution commuting with its witnessing involution.
Then there is a conjugacy-invariant family $\mathscr S$ of actual
local $2$-components such that
\begin{enumerate}
\item $J/O(J)\cong T$ for every $J\in\mathscr S$;
\item every forward GS correspondence from every occurrence of a
member of $\mathscr S$ is isomorphic, with target in $\mathscr S$;
\item some $Y,Y^s\in\mathscr S$ are distinct $2$-components of
$C_G(z)$, where $s,z$ are commuting involutions.
\end{enumerate}
\end{proposition}

\begin{proof}
For this proof, call $(a,J,u)$ an \dfn{interchanged triple} when $J$ is GS-maximal of type $T$,
$J$ is a $2$-component of $C_G(a)$, and $u$ is an involution commuting
with $a$ with $J^u\ne J$. Every forward GS target of such a $J$
is again GS-maximal of type $T$. Moreover, GS maximality implies
pointed maximality at every occurrence by \cref{lp:lem:gs-foote}.
Thus, these components lie in $\mathcal F_T$, and the family rank hypothesis gives $J/O(J)\cong T$.

Maximize $\rho(a,J)$ over all interchanged triples, and call the maximum
$\rho_0$. Choose a maximizing triple $(z,Y,s)$. If any occurrence
$(a,J)$ of a GS-maximal component of type $T$ has
$\rho(a,J)\geq\rho_0$, then every correspondence from it is
isomorphic. Indeed, for a nonisomorphic correspondence choose the
Sylow group in \cref{lp:lem:rank-increase} to contain its two
witnesses. That lemma gives a target $K$ at $e$ with $K^a\ne K$
and $\rho(e,K)>\rho_0$. The triple $(e,K,a)$ is an interchanged triple,
contrary to the definition of $\rho_0$.

Isomorphic correspondences reverse by \cref{lp:lem:reverse}.
Let $\mathcal I(Y)$ be the set of local $2$-components joined to
$Y$ by a finite chain of isomorphic GS correspondences, where the
witnessing involutions may change between edges. Reversibility makes
this an equivalence class; every member is GS-maximal of type $T$.
Optimize $(\rho(a,J),\nu(a,J))$ over all $J\in\mathcal I(Y)$ and
all involutions $a$ for which $J$ is a $2$-component of
$C_G(a)$. Its first coordinate is at least $\rho_0$. The preceding
paragraph gives the isomorphic correspondences needed for
\cref{lp:lem:gs-criterion}; exactly the Sylow-order argument in
\cref{lp:lem:optimized} supplies the remaining hypothesis. Thus,
every edge in every forward GS chain from this optimized $J$ is
isomorphic.

There is an isomorphic path from $J$ back to $Y$. Appending any
forward chain from $Y$ shows that all of its edges are isomorphic.
Define
\[
 \mathscr S=\{K^g: g\in G,\quad
     Y=J_0\longrightarrow_{\rm GS}J_1\longrightarrow_{\rm GS}
        \cdots\longrightarrow_{\rm GS}J_n=K
     \text{ for some }n\geq0\}.
\]
The witnesses in this definition are chosen separately for each edge.
Conjugation preserves the correspondence relation, so the same
isomorphic-transport assertion holds from every occurrence of every
member. Both $Y$ and $Y^s$ belong to $\mathscr S$, and their original
interchanged triple supplies the last assertion.
\end{proof}

\section{Marked Subgroups}
\label{lp:sec:marked}

To carry the comparison information into proper subgroups, we
enlarge our family to include perfect subgroups detected by its
components. These will be called marked subgroups. This construction
organizes the component comparisons needed for the application of
Solomon's method \cite{Solomon}; the defining marking condition
keeps its connection to the chosen family explicit.

Fix the conjugacy-invariant family $\mathscr S$ supplied by
\cref{lp:prop:IT}. Its members have quotient $T$ modulo their
odd cores, and every forward GS correspondence from every occurrence
of a member is isomorphic and has its target in $\mathscr S$.
Recall that $M_U=C_M(U)^{(\infty)}$ for $U\leq\CC_G(M)$. By \cref{lp:lem:fixed-layer}, this subgroup covers $M/O(M)$.
The construction uses the following control on normal closures:
under the stated hypotheses, the image of $W$ is a single component.

\begin{lemma}
\label{lp:lem:normal-closure}
Let $\pi:A\to A/O(A)$, and let $P\leq W\leq A$ be perfect.
Suppose $\pi(P)=X$ is an ordinary component of $A/O(A)$ and
\[
 W=\langle P^W\rangle R
 \quad\text{for some odd-order normal subgroup }R\unlhd W.
\]
Then $\pi(W)=X$. If $X\cong T$, then
$W=P\,O(W)$ and $W/O(W)\cong T$.
Furthermore, a perfect odd-by-$T$ subgroup containing a simple
component $X\cong T$ of its ambient group equals $X$.
\end{lemma}

\begin{proof}
Set $V=\pi(W)$ and $N=\langle X^V\rangle$. The quotient $V/N$ is
perfect and odd, hence trivial by the odd-order theorem. Each conjugate
of $X$ is an ambient component, so $V=N\leq E(A/O(A))$. Components
are normal in the layer; consequently $V$ normalizes $X$ and $V=X$.
When $X$ is simple, $W\cap O(A)=O(W)$, which proves the assertions
about $W$.

For the last assertion, write $W$ for the perfect odd-by-$T$ subgroup.
The simple subgroup $X$ injects into and covers $W/O(W)$, so
$W=XO(W)$. Its normal closure $N=\langle X^W\rangle$ satisfies
$W=NO(W)$; perfectness and the odd-order theorem give $W=N$.
Again $N$ lies in the ambient layer, in which $X$ is normal. Thus,
$W=X$.
\end{proof}

A marking records agreement with a member of $\mathscr S$ in an
involution centralizer after its odd core has been removed.

\begin{definition}
A perfect subgroup $M\leq G$ is \dfn{marked} if $M/O(M)\cong T$
and there are an involution $a\in\CC_G(M)$ and a member
$S_a\in\mathscr S$ such that $S_a$ is a $2$-component of
$C_G(a)$ and
\begin{equation}
 M_a O(C_G(a))=S_a O(C_G(a)).
 \label{eq:marking}
\end{equation}
Write $\mathscr F$ for this conjugacy-invariant family. The involution
$a$ is a \dfn{marking witness}. Every member of $\mathscr S$ is
marked, using any witnessing involution at which it occurs as a local component.
\end{definition}

The choice of a marking witness is flexible: every involution in
the action kernel can serve, and nontrivial $2$-subgroups of that
kernel also give a single containing component.

\begin{lemma}[Transport of markings]
\label{lem:ST}
Let $M\in\mathscr F$. Every involution of $\CC_G(M)$ is a
marking witness. For every \emph{nontrivial} $2$-subgroup
$U\leq\CC_G(M)$ there is a single marked $2$-component $S_U$
of $C_G(U)$ such that
\begin{equation}
 \left\langle M_U^{\,\Ltwo(C_G(U))}\right\rangle
   =S_U=O(S_U)M_U.
 \label{eq:ST}
\end{equation}
\end{lemma}

\begin{proof}
Suppose first that $a$ witnesses the marking, and put
$R=O(C_G(a))$. Since $S_a\unlhd S_aR$ and the quotient by $S_a$
is odd, perfectness in \eqref{eq:marking} gives
\[
 M_a\leq S_a,\qquad S_a=O(S_a)M_a.
\]
Let $v\in\CC_G(M)$ be an involution commuting with $a$.
It normalizes $M_aR$, hence its unique $2$-component $S_a$, and acts
trivially on $S_a/O(S_a)$ because $M_a$ covers that quotient.
If $v\ne a$, \cref{lp:prop:IT} supplies a single isomorphic correspondent
$S_v\in\mathscr S$ at $v$. The group $M_{\langle a,v\rangle}$
lies in $(S_a)_v\leq S_v$ and still maps onto $T$. Its image in
$C_G(v)/O(C_G(v))$ is therefore the simple component represented
by $S_v$. The image of $M_v$ is perfect odd-by-$T$ and contains that
component. \cref{lp:lem:normal-closure} makes its image exactly that
component, proving \eqref{eq:marking} at $v$. The case $v=a$ needs no
correspondence.

For an arbitrary involution $u\in\CC_G(M)$, choose a Sylow
$2$-subgroup of $\CC_G(M)$ containing $u$, and conjugate $a$ into
it by an element of $\CC_G(M)$. This preserves $M$ and its
marking. A central involution of that Sylow subgroup connects the
conjugated witness to $u$ by two commuting steps. Hence every such $u$
is a witness.

Now take $1\ne U\leq\CC_G(M)$ and
$u\in\Omega_1(Z(U))^{\#}$. In $A=C_G(u)$, put
$\bar A=A/O(A)$. The image of $M_u$ is a simple component
$K\cong T$ of $\bar A$, and $\bar U$ centralizes $K$. Intersecting
a subnormal chain shows that $K$ is a component of
$C_{\bar A}(\bar U)$. Odd-kernel fixed-point lifting gives an
epimorphism
\[
 C_G(U)=C_A(U)\longrightarrow C_{\bar A}(\bar U)
\]
with odd kernel. Its canonical $2$-component lift $S_U$ contains
$M_U$ and satisfies $S_U=O(S_U)M_U$. Indeed, $M_U$ maps onto $K$,
and every perfect subgroup of the full inverse image lies in its
perfect residual. Since $u$ centralizes $S_U$ and its image in $\bar A$
is $K$, the original witness $u$ marks $S_U$ as well.

Finally $S_U\unlhd\Ltwo(C_G(U))$. The normal closure of $M_U$ in
that layer lies in $S_U$ and covers $S_U/O(S_U)$. Its quotient in
$S_U$ is both odd and perfect, and hence trivial. This proves
\eqref{eq:ST}.
\end{proof}

The restriction $U\ne1$ is essential to the use made of this lemma.
No assertion that a marked subgroup lies in a global component of $G$
has been obtained.

\subsection{Comparisons in proper subgroups}
\label{lp:sec:relative}

The local $B$-property gives stronger control inside proper
subgroups: components with marked lifts have only identity
correspondences in their odd core quotient.

Fix $H<G$, write $\pi:H\to\bar H=H/O(H)$, and use bars for images. A \dfn{relative GS correspondence} means a correspondence from \cref{def:relations} with ambient group $\bar H$. The local $B$-property from \cref{lp:lem:local-b} applies
in the $\mathcal K$-group $\bar H$, which has trivial odd core. Its local
$2$-components are therefore ordinary quasisimple components. Their centers may have odd order; in particular, quasisimple central extensions of $A_6$ and $A_7$ by a cyclic group of order three must be allowed.

The marking of the canonical lift is the hypothesis that forces
this equality of subgroups.

\begin{lemma}[Relative identity]
\label{lp:lem:RI}
Let $A$ be an ordinary component of $C_{\bar H}(\bar a)$, and
suppose its canonical perfect lift
\[
 P=\bigl(\pi^{-1}(A)\bigr)^{(\infty)}
\]
is marked. Every relative GS correspondence $A\longrightarrow K$
in $\bar H$ is the identity subgroup correspondence:
\begin{equation}
 K=K^{\bar a}=A.
 \label{lp:eq:RI}
\end{equation}
This holds at every occurrence of $A$, including after changing its
witnessing involution.
\end{lemma}

\begin{proof}
Let commuting involutions $\bar a,\bar b$ witness the correspondence.
An automorphism of a perfect group acting trivially modulo its center
is trivial. Thus, $\bar b$ centralizes $A$, and the correspondence gives
$A\leq\bar W=KK^{\bar a}$.
Lift $\langle\bar a,\bar b\rangle$ across the odd kernel to commuting
involutions $a,b\in H$. Then $b\in\CC_G(P)$. Let $W$ be the
perfect residual of the inverse image of $\bar W$ in $C_H(b)$.
Fixed-point lifting gives $P_b\leq W$ and $\pi(P_b)=A$.

The normal closure of $A$ in $\bar W$ is $\bar W$. In the
one-component case this follows from quasisimplicity. In the two-factor
case $\bar a$ exchanges the factors and fixes $A$ pointwise, so $A$
has nontrivial projection modulo the center on both. Its normal closure covers both
simple factors and therefore the perfect central product itself.
It follows that
\[
 W=\langle P_b^W\rangle\,(W\cap O(H)).
\]
By \eqref{eq:ST}, the image of $P_b$ in
$C_G(b)/O(C_G(b))$ is a simple component. Apply
\cref{lp:lem:normal-closure} in $C_G(b)$ to obtain
$W=P_bO(W)$. Projecting into $\bar H$ gives
$\bar W=A\pi(O(W))$. The normal odd subgroup $\pi(O(W))$ of the
semisimple group $\bar W$ is central. Since $\bar W$ is perfect,
$\bar W=A$, proving \eqref{lp:eq:RI}. The proof depends only on the
canonical lift of the subgroup $A$, and hence applies to any
choice of its witnessing involution.
\end{proof}

Marked subgroups of $H$ give the relative components to which this
identity property applies.

\begin{lemma}
\label{lp:lem:relative-lift}
Let $M\in\mathscr F$, with $M\leq H<G$, and let
$a\in H\cap\CC_G(M)$ be an involution. There is an ordinary
component $A=\pi(M_a)$ of $C_{\bar H}(\bar a)$ whose
canonical perfect lift is marked. Moreover $A/Z(A)\cong T$ and
$Z(A)$ has odd order.
\end{lemma}

\begin{proof}
Choose the marking $S_a$ from \cref{lem:ST}, and set
\[
 I=C_H(a)\cap\bigl(S_aO(C_G(a))\bigr),\qquad
 J=I^{(\infty)}.
\]
The product $S_aO(C_G(a))$ is subnormal in $C_G(a)$ because its image modulo $O(C_G(a))$ is a component. Intersecting
its subnormal chain with $C_H(a)$ shows that $I$ is subnormal there.
Its image in $C_G(a)/O(C_G(a))$ is $T$, since $M_a\leq I$ covers
that component. Consequently $J$ is a $2$-component of $C_H(a)$,
contains $M_a$, and is perfect odd-by-$T$.

The odd-kernel epimorphism
$C_H(a)\to C_{\bar H}(\bar a)$ sends $J$ to a relative
$2$-component $A$. Local $B$ in $\bar H$ makes $A$ quasisimple;
its odd core is its odd center and its simple quotient is $T$.
Since $J=M_aO(J)$, one has $A=\pi(M_a)Z(A)$; perfectness therefore
gives $A=\pi(M_a)$.
The canonical lift $P=(\pi^{-1}(A))^{(\infty)}$ contains $J$ and
is perfect odd-by-$T$. Since $a$ centralizes $J$, the group $P_a$
contains $J$. Its image in $C_G(a)/O(C_G(a))$ is perfect odd-by-$T$
and contains the simple component represented by $J$. The last clause
of \cref{lp:lem:normal-closure} makes that image exactly this
component. Thus, $a$ marks $P$, as required.
\end{proof}

\section{Containment in Components of Proper Subgroups}
\label{lp:sec:absorption}

Aschbacher's component theorem \cite[Theorem~9.7]{Aschbacher1975}
and the recognition theorem of Aschbacher--Seitz
\cite[Theorem, p.~440]{AschbacherSeitz} provide the main inputs here.
Together with relative identity, they place a relative component
with a sufficiently large centralizer in the layer of the whole
proper quotient. A subgroup $Q$ of a group $B$ is \dfn{tightly embedded} if $|Q|$ is even and $|Q\cap Q^g|$ is odd whenever $Q^g\ne Q$. A quasisimple subgroup $A\leq B$ is \dfn{standard} if $C_B(A)$ is tightly embedded, $N_B(A)=N_B(C_B(A))$, and $[A,A^g]\ne1$ for every $g\in B$.

\begin{lemma}[The rank-three criterion]
\label{lp:lem:rank-three}
In \cref{lp:lem:RI}, if $m_2(C_{\bar H}(A))\geq3$, then $A$
is an ordinary component of $\bar H$. In fact $A\cong T$.
\end{lemma}

\begin{proof}
Write $B=\bar H$. First, $A$ is a component of $C_B(v)$
for every involution $v\in C_B(A)$. For $v$ commuting with the
current witnessing involution, $L_{2\prime}$-balance supplies a GS correspondence; \eqref{lp:eq:RI} makes its target $A$. For arbitrary
$v$, conjugate the witnessing involution within $C_B(A)$ into a Sylow $2$-subgroup
containing $v$, and use a central involution of that Sylow subgroup to
connect the witnesses. These conjugations fix $A$, and its canonical
lift remains marked.

% Source audit: verify the original maximality definition on p. 88 and
% Hypotheses 9.1, 9.4(2), and Theorem 9.7 against Aschbacher (1975).
We now verify Aschbacher's original maximality
\cite[\S1, p.~88]{Aschbacher1975}. His set $\mathscr L$ consists of
ordinary local components, and $A<^*K$ means that, for an involution
$t$, $A$ is a component of $C_B(t)$, $A\leq K$, and $K=[K,t]$.
If such a successor $K$ existed, choose an involution $b$ witnessing
$K$ as a local component. Then $b$ centralizes $A$, so the preceding
paragraph makes $A$ another component of $C_B(b)$. Nested
components are equal; it follows that $A=K$, contradicting the fact that $K=[K,t]$ and
$[A,t]=1$. Hence $A$ has the maximality required in Aschbacher's theorem.

Choose a fourgroup $U\leq C_B(A)$. Each nonidentity element of $U$
has $A$ as a component in its centralizer. Choosing a witnessing involution
in $U^{\#}$ gives exactly Hypothesis~9.4(2) of
\cite{Aschbacher1975}. In the notation of that paper, $O_{2',E}(X)$ is the inverse
image of $E(X/O(X))$ in $X$. Hypothesis~9.1 there, namely
$O_{2',E}(C_B(t))=O(C_B(t))E(C_B(t))$ for every involution $t$,
follows from local $B$ in $B$: every $2$-component of an involution
centralizer is ordinary.
Theorem~9.7 of that paper now applies. Its rank-one alternative is
excluded because an odd central cover of $T$ has $2$-rank two.
Its alternative in which the Sylow $2$-subgroups of $C_B(A)$ are dihedral is also excluded, since a dihedral $2$-group has $2$-rank at most two. Apart from the global
component conclusion, Theorem~9.7 gives its first alternative, including
the absence of commuting conjugates of $A$. We explain explicitly why
this makes $A$ standard here. If an involution $v$ centralizes both
$A$ and $A^g$, the identity-correspondence argument above makes both
components of $C_B(v)$. They are equal or commute, so they
are equal. Thus, a conjugate of $C_B(A)$ meeting it in even order
has $A^g=A$. In particular
$N_B(C_B(A))=N_B(A)$, and $C_B(A)$ is tightly embedded. These properties show that $A$ is standard.

Suppose now that $A$ is standard but not normal in $B$, and put
$X=\langle A^B\rangle$. We apply the theorem of Aschbacher--Seitz
\cite[Theorem, p.~440]{AschbacherSeitz}, which classifies standard
subgroups of known simple type in a group with trivial odd core
when their centralizer has $2$-rank at least two. Here
$O(B)=1$ because $B=H/O(H)$; the preceding argument establishes
that $A$ is standard; and $A/Z(A)\cong T$ is a known simple group.
Finally, our hypothesis $m_2(C_B(A))\ge3$ supplies the required
centralizer rank. Thus, this application falls within the scope of
that theorem. For these tops, its nonnormal alternatives give the
following possible pairs of isomorphism types of $A$ and $X$:
\[
 (A_n,A_{n+4}),\quad(A_5,M_{12}),\quad(A_5,J_2),
\]
where $n\in\{5,6,7\}$, $M_{12}$ is the degree-twelve Mathieu
group, and $J_2$ is the second Janko group. In particular, $X$ is simple.
If $C_B(X)$ contained an involution, it would centralize $A$ and
every $B$-conjugate of $A$. Tight embedding and
$N_B(C_B(A))=N_B(A)$ would then make $A$ normal in $B$.
Thus, $C_B(X)$ has odd order; it is normal in $B$, so is trivial.
Consequently $X\le B\le\Aut(X)$.

Choose $Q\in\Syl_2(C_B(A))$ and $a\in\Inv(Z(Q))$, and extend
$Q$ to $S\in\Syl_2(C_B(a))$. Then $C_S(A)=Q$, and the first
paragraph makes $A$ a component of $C_B(a)$. The centralizer
calculation \cite[Proposition~2.1(1)]{GilmanSolomon} now gives
$m_2(Q)\le2$, a contradiction. Thus, $A$ is normal in $B$ in
the standard case as well, and is a global component in every case.
Finally its center is odd, and the product of the centers of its
conjugate components is an odd normal subgroup of $B$. Since
$O(B)=1$, this center is trivial and $A\cong T$.
\end{proof}

Other marked components can supply the required centralizer rank.
With only two components, an additional involution in their common
action kernel is needed; we record both cases in one definition.

\begin{definition}
\label{lp:def:balanced}
For $N\leq G$, let
\[
 D(N)=\prod\{K:K\text{ is a marked }2\text{-component of }N\},
 \qquad N_0=O_{2',2}(N)\Ltwo(N).
\]
Let $r(N)$ be the number of marked $2$-components of $N$, including $r(N)=0$ if there are none. The empty product in the definition of $D(N)$ is $1$. We call $N$ \dfn{$\mathscr F$-balanced} if $r(N)\geq2$ and either $r(N)\geq3$ or $\CC_{N_0}(D(N))$ has even order. Here $\CC_{N_0}(D(N))$ is the kernel of the action on $D(N)/O(D(N))$. This condition concerns the marked family; it is different from the negation of the unbalanced-group condition in the overview.
\end{definition}

A marked $2$-component of a subgroup $H$ has a simple image
isomorphic to $T$ in $H/O(H)$: its image is quasisimple, and its odd
center generates an odd normal subgroup there under conjugation, so
that center is trivial. Its canonical perfect lift is the original
$2$-component.
The usefulness of $\mathscr F$-balancedness is its persistence under
enlargement, with distinct marked components remaining distinct.

\begin{lemma}
\label{lp:lem:balanced-inheritance}
If $N$ is $\mathscr F$-balanced and $N_0\leq H<G$, then each marked component
of $N$ lies in a marked component of $H$. Distinct marked components
of $N$ lie in distinct marked components of $H$, and $H$ is $\mathscr F$-balanced.
\end{lemma}

\begin{proof}
Write $D(N)=K_1\cdots K_r$. Each $K_i$ has an elementary abelian
$2$-group $E$ of rank at least three in the kernel of its action on the quotient
inside $N_0$. If $r\geq3$, two opposite factors give rank four
modulo the odd core, and odd-kernel lifting supplies $E$. If $r=2$,
an opposite fourgroup and an involution in the common kernel give rank
three. The common-kernel involution is independent of the opposite
factor because the latter has centerless simple quotient. The same
odd-kernel lifting gives the required elementary abelian subgroup.

Choose $a\in E^{\#}$ and form the relative component $A$ associated
with $(K_i)_a$ by \cref{lp:lem:relative-lift}. The image of $E$
centralizes $A$: its action is trivial modulo the center of the perfect
group $A$, hence trivial. The image of $E$ retains rank at least three
across $O(H)$. \cref{lp:lem:rank-three} makes $A\cong T$ a global
component of $\bar H$. The image of $K_i$ contains $A$ and is perfect
odd-by-$T$, so \cref{lp:lem:normal-closure} makes that image $A$.
Thus, $K_i$ lies in the canonical marked component lift of $A$ in $H$.

Distinct old factors have commutator of odd order. If their images
became the same simple factor, that commutator would map onto $T$,
which is impossible. There are therefore at least $r$ marked factors
in $H$. Only the two-factor $\mathscr F$-balancedness condition needs checking.
An old common-kernel involution survives in $\bar H$ and centralizes
both new simple factors. If their common centralizer in
$O_2(\bar H)E(\bar H)$ had odd order, then $O_2(\bar H)=1$ and
there could be no additional component. Consequently $F^*(\bar H)$
would be exactly those two centerless simple factors. The surviving
involution would centralize $F^*(\bar H)$, contradicting its
self-centralizing property. This gives an even common kernel in the
preimage $H_0$, and $H$ is $\mathscr F$-balanced.
\end{proof}

Within an $\mathscr F$-balanced proper subgroup, a marked subgroup
can be placed in a component whenever its action kernel there
contains an involution.

\begin{lemma}
\label{lp:lem:absorb}
Let $H<G$ be $\mathscr F$-balanced, let $M\in\mathscr F$ satisfy $M\leq H$,
and suppose $H\cap\CC_G(M)$ contains an involution. Then $M$
lies in a single marked $2$-component of $H$.
\end{lemma}

\begin{proof}
Choose such an involution $a$, and let $A$ be the relative ordinary
component supplied by \cref{lp:lem:relative-lift}. Work in
$B=H/O(H)$. By $L_{2'}$-balance, $A\leq E(B)$. Modulo $Z(E(B))$, the layer is a direct product of simple groups. We take the support of $A$ in this quotient. Since $A$ is a component of $C_B(\bar a)$, its support lies in one component of $E(B)$ or in a pair of components interchanged by $\bar a$. In the
latter case its image modulo the center is diagonal on that pair. The canonical lift of $A$
is marked, so \eqref{lp:eq:RI} applies.

Suppose a marked global component of $B$ lies outside this support.
The witnessing involution permutes the marked components and preserves the support.
An outside orbit has length one or two and supplies an involution $b$
fixed by $\bar a$. For a two-factor orbit use the diagonal fixed group.
For a fixed factor, the parity of the orbit sizes gives an even-order fixed subgroup. This $b$ centralizes the entire
support of $A$. A support component is therefore a component
of $C_B(b)$ and is the target of a relative GS correspondence from
$A$. Equation~\eqref{lp:eq:RI} forces $A$ to be that global component.
If $b=\bar a$, the same conclusion follows directly by nesting the
two components of $C_B(\bar a)$.

If there is no outside marked factor, $\mathscr F$-balancedness leaves exactly two
marked global factors, forming the exchanged support of $A$.
The common kernel in $O_2(B)E(B)$ has even order and is normalized
by $\bar a$. Its fixed subgroup has even order, so it contains an
involution $b$ centralizing both factors and commuting with $\bar a$.
It is distinct from $\bar a$, which exchanges the factors. Again a
relative correspondence from $A$ to a support factor contradicts
\eqref{lp:eq:RI}. Thus, in every case $A$ is a global component.
Its center is odd and $O(B)=1$, so $A\cong T$. The image of $M$
is perfect odd-by-$T$ and contains $A$ through the image of $M_a$.
\cref{lp:lem:normal-closure} makes that image exactly $A$.
Perfectness puts $M$ in the canonical perfect lift of $A$, which is
marked by construction. This proves the assertion.
\end{proof}

Both lemmas apply to proper subgroups. Their use of \eqref{eq:localB} follows from the $\K$-properness of $G$.
\section{An Embedding Criterion}
\label{lp:sec:embedding}

We now show that a proper $\mathscr F$-balanced subgroup
$M=N_G(D(M))$ cannot contain the centralizers in $G$ of
all involutions belonging to the individual components of $D(M)$.
The proof uses an embedding criterion of Aschbacher,
which we recall before establishing the lemma.

For an element or a subgroup $U$, abbreviate $C_G(U)$ to $C_U$ and
$\Ltwo(C_U)$ to $L_U$. A \dfn{pure involution} of a product of
$2$-components means an involution belonging to one of its individual
$2$-components.
% Source audit: confirm the full hypotheses and conclusion of Solomon's
% Theorem 2.8, p. 572, against the original paper.
We use the following embedding criterion, proved by Aschbacher and
stated as \cite[Theorem~2.8, p.~572]{Solomon}. Suppose $D\unlhd M\leq G$
is a product $A_1\cdots A_r$ of $2$-components of $M$, and put
$\bar A_i=A_iO(D)/O(D)$. Assume that
\begin{enumerate}[label=(\roman*)]
\item if $t,t^g\in M\setminus Z(G)$ are $2$-elements, $t$ acts trivially
on $\bar A_1$, and $t^g$ acts trivially on some $\bar A_j$, then $g\in M$;
\item if $X\leq M^g$ and $A_1\leq O(D)X$, then $g\in M$.
\end{enumerate}
Then $M=G$, or $r=1$, or $r=2$ and $m_2(A_1)=m_2(A_2)=1$.
We will verify the stronger symmetric versions of the two hypotheses,
with any component in place of $A_1$. Since $G$ is nonabelian simple,
every nonidentity $2$-element of $G$ is noncentral.

The number and $2$-rank of our marked components exclude the
exceptional conclusions. Containment of all pure-involution
centralizers will supply the hypotheses of the criterion.

\begin{lemma}[Embedding criterion]\label{lp:lem:embedding}
Let $M<G$ be $\mathscr F$-balanced, put $D=D(M)=L_1\cdots L_r$, and suppose
$M=N_G(D)$. If we have
\begin{equation}\label{lp:eq:pure-centralizers}
C_G(x)\leq M
\end{equation}
for every $x\in\Inv(L_i)$ and every $1\leq i\leq r$, then a contradiction follows.
\end{lemma}

\begin{proof}
Here $r\geq2$, each $L_i/O(L_i)\cong T$, and $m_2(L_i)=2$.
We give the component-control argument of
\cite[Lemma~3.13, pp.~590--591]{Solomon}, retaining the extra details
needed for the marked family.

Let $1\ne t\in\CC_M(L_i)$ be a $2$-element. The fixed-point subgroup
$(L_i)_{\langle t\rangle}$ has quotient $T$, so it contains a fourgroup
$B$. Coprime generation in the odd group $O(C_t)$ and
\eqref{lp:eq:pure-centralizers} give
\[
 O(C_t)=\langle C_{O(C_t)}(b):b\in B^\#\rangle\leq M.
\]
We also have $N_G(B)\leq M$. To see this, put
$H=(L_i)_{\langle t\rangle}$ and write bars for images
in $H/O(H)\cong T$. Since $O(H)$ has odd order, the
map $B\to\bar B$ is an isomorphism. By
\cref{lem:small-top-facts}, there is an element of
$N_T(\bar B)$ inducing a $3$-cycle on $\bar B^\#$.
Choose a lift $h\in H$. Then $B$ and $B^h$ are
complements to $O(H)$ in $O(H)B$. By the conjugacy
part of the Schur--Zassenhaus theorem, we may multiply
$h$ by an element of $O(H)$ to obtain
$c\in N_H(B)$ inducing this $3$-cycle on $B^\#$.

Now let $g\in N_G(B)$. A permutation of the three
elements of $B^\#$ either fixes a point or is a
$3$-cycle. Thus, for some $k\in\{0,1,2\}$, the
element $gc^k$ fixes an element $b\in B^\#$.
Since $b\in L_i$, hypothesis
\eqref{lp:eq:pure-centralizers} gives
$gc^k\in C_G(b)\leq M$. Also $c\in H\leq M$,
so $g\in M$, as required.

By \cref{lem:ST}, the group $(L_i)_{\langle t\rangle}$ covers the quotient by the odd core of a unique component of $L_t$. The other components of
$L_t$ centralize that quotient. Conjugacy of Sylow $2$-subgroups across
the odd kernel gives
\[
 O(C_t)L_t
 =O(C_t)(L_i)_{\langle t\rangle}
   N_{O(C_t)L_t}(B).
\]
Consequently, we have
\begin{equation}\label{lp:eq:kernel-layer-containment}
O(C_t)L_t\leq M
\end{equation}
for every nonidentity $2$-element $t\in\CC_M(L_i)$.

We next prove the second condition of the embedding criterion. Suppose
$X\leq M^g$ and $L_j\leq O(D)X$. Replace $X$ by
$(X\cap O(D)L_j)^{(\infty)}$. It is perfect odd-by-$T$, still covers
$L_j/O(L_j)$, and remains in $M^g$. Every involution of this new $X$
is $O(D)$-conjugate to an involution of $L_j$. Hence
$C_G(x)\leq M$ for $x\in\Inv(X)$. A fourgroup in $X$, acting on the
odd normal subgroup $O(M^g)$, gives
\begin{equation}\label{lp:eq:odd-conjugate-containment}
 O(M^g)\leq M.
\end{equation}

\medskip
\noindent{\bf Case 1.} $X\leq D^g$.
The image of $X$ in $D^g/O(D^g)\cong T^r$ is diagonal on a nonempty
set of factors. To see this, every nontrivial projection is perfect
odd-by-$T$ and has order at most $|T|$, so it is all of $T$; the odd
core has trivial image in every such projection.

If the support is all factors, the images of
$C_{D^g}(x)$, $x\in\Inv(X)$, generate $T^r$. In fact, for a prescribed
coordinate involution there is a diagonal involution with that
coordinate, and the coordinate involution centralizes it. Fixed-point
lifting across $O(D^g)$ realizes these elements in the displayed
centralizers. Each copy of $T$ is generated by its involutions, and
\eqref{lp:eq:odd-conjugate-containment} absorbs the odd core. Thus,
$D^g\leq M$. \cref{lp:lem:absorb}, using kernel involutions from
opposite factors, puts every factor of $D^g$ in a marked factor of
$M$. Hence $D^g\leq D$, so equality of orders gives $D^g=D$ and
$g\in N_G(D)=M$.

If a factor $K_0$ of $D^g$ is unused, $X$ acts trivially on
$K_0/O(K_0)$. Apply \eqref{lp:eq:kernel-layer-containment} in $M^g$ to
$x\in\Inv(X)$. This gives $L_x\leq M^g$. The subgroups defined by taking fixed points and perfect residuals of the factors
$L_i$, $i\ne j$, lie in $L_x$ and cover their quotients, while $X$
covers the $j$th quotient. Therefore
$D\leq\langle O(D),M^g\rangle$. Choose a fourgroup $U\leq X$ and a fourgroup
$E\leq C_{K_0}(U)$; the latter exists by odd-kernel fixed-point lifting.
Then $E\leq M$, since it centralizes $U$, whereas $C_G(e)\leq M^g$
for every $e\in E^\#$ by \eqref{lp:eq:pure-centralizers} in $M^g$.
Coprime generation gives $O(D)\leq M^g$. Thus, $D\leq M^g$, and
\cref{lp:lem:absorb} in $M^g$ gives $D\leq D^g$. Again $g\in M$.

\medskip
\noindent{\bf Case 2.} $X$ permutes the factors of $D^g$ nontrivially.
There is a fourgroup $U\leq X$ acting nontrivially on the factors:
the image of $X$ is generated by images of involutions, and each
involution extends to a fourgroup. Some $U$-orbit $\Omega$ has size
two or four. In either case
\begin{equation}\label{lp:eq:permutation-generation}
 \langle C_{T^\Omega}(u):u\in U^\#\rangle=T^\Omega.
\end{equation}
For a two-element orbit, a swapping involution has a diagonal fixed
subgroup $T$. A kernel involution has a nonidentity fixed element in
one coordinate: an involution acting on an even-order group has an
even-order fixed subgroup. Conjugating this coordinate element by the
diagonal generates the coordinate simple group, and then both factors.
For a four-element orbit, identify the coordinates along the regular
$U$-action. Centralizers of the three involutions contain diagonals on
pairs of coordinates. Commutators of two such diagonals on intersecting
pairs isolate one coordinate, and perfection generates all four
coordinates. These arguments are unchanged by the initial choices of
coordinate identifications.

All the lifted centralizers in \eqref{lp:eq:permutation-generation} lie in
$M$, and \eqref{lp:eq:odd-conjugate-containment} absorbs the odd kernels.
Thus, the corresponding product of factors of $D^g$ lies in $M$.
By \cref{lp:lem:absorb}, each such factor lies in a marked factor
of $D$ and covers its simple quotient. Taking one of them as the new
$X$ reduces to Case 1.

\medskip
\noindent{\bf Case 3.} $X$ normalizes every factor of $D^g$.
Choose a fourgroup $U\leq X$ and a factor $K_1$ of $D^g$. The perfect
image of $X$ on $K_1/O(K_1)$ lies in $\operatorname{Inn}(T)$, because $\Out(T)$ is solvable by \cref{lem:small-top-facts}. Its odd-by-$T$ structure then
forces this image to be either trivial or all of $\operatorname{Inn}(T)$.
In the latter case the image of $U$ is a fourgroup. It follows, with
odd-kernel lifting in either case, that
\[
 \langle C_{K_1}(u):u\in U^\#\rangle
 \quad\hbox{contains a fourgroup }E_1.
\]
Every displayed centralizer lies in $M$, so $E_1\leq M$. Its pure
involution centralizers lie in $M^g$. Thus, coprime generation gives
$O(M)\leq M^g$, and consequently $L_j\leq M^g$.

Every generator used to construct $E_1$ fixes an involution whose image
in $D/O(D)$ has support precisely $L_j$. Hence it normalizes the actual
factor $L_j$, and $E_1$ normalizes $\CC_M(L_j)$. This group is even,
as it contains the images of opposite factors. A $2$-group acting on an
even-order finite group has an even-order fixed subgroup. Choose
\[
 z\in\Inv\bigl(C_{\CC_M(L_j)}(E_1)\bigr).
\]
Since $z$ centralizes a pure involution of $E_1\leq K_1$, it belongs to
$M^g$. \cref{lp:lem:absorb} in $M^g$ now puts $L_j$ in $D^g$.
Taking $X=L_j$ reduces to Case 1. We have proved
\begin{equation}\label{lp:eq:embedding-cover}
 X\leq M^g,\quad L_j\leq O(D)X\quad\Longrightarrow\quad g\in M.
\end{equation}

Finally suppose $t\in\CC_M(L_i)$ and
$t^g\in\CC_M(L_j)$ are nonidentity $2$-elements. Conjugating
\eqref{lp:eq:kernel-layer-containment} at $t$ puts $L_{t^g}$ in $M^g$.
The fixed-point subgroup $(L_j)_{\langle t^g\rangle}$ belongs to this layer and
covers $L_j/O(L_j)$, by \cref{lem:ST}. It supplies the subgroup
$X$ in \eqref{lp:eq:embedding-cover}. Thus, $g\in M$, proving the first
condition as well. The embedding criterion contradicts $M<G$,
$r\geq2$, and $m_2(L_i)=2$.
\end{proof}

\section{The Signalizer Construction}
\label{sec:solomon}

This section develops the signalizer argument in Solomon's
maximal-$2$-component method \cite{Solomon} for the marked family.
Goldschmidt's signalizer functor theorem \cite{Goldschmidt} assembles
compatible odd-order subgroups of involution centralizers into one
odd-order group. The later recovery of this group as the odd core
of its normalizer follows Solomon's argument
\cite[Lemma~3.11]{Solomon}, with the component containments written
out below.

Suppose a pair of components interchanged by an involution exists. Choose an $\mathscr F$-balanced subgroup $N$
for which the number $r(N)$ of marked $2$-components is as large as
possible. Every $\mathscr F$-balanced subgroup is proper, since the simple group
$G$ has only one global $2$-component.
Write
\[
 D(N)=K_1\cdots K_r,\qquad
 N_0=O_{2',2}(N)\Ltwo(N),\qquad
 Q_i=\CC_{N_0}(K_i).
\]
Such an $N$ exists: the original centralizer contains the two marked
components $Y,Y^s$, and its central involution supplies the additional
common-kernel involution. $\mathscr F$-balancedness gives $m_2(Q_i)\geq3$.

For $i\ne j$, choose commuting fourgroups $F=V\leq K_i$ and
$E=B_0\leq K_j$. Such a pair exists by fixed-point lifting on
$K_j$ under a fourgroup of $K_i$.
Put $Q=\CC_{N_0}(K_iK_j)$. The selected factors are normal in
$N_0$, with centerless simple images modulo $O(N)$, so $Q$ is
normal in $N_0$ and $Q\cap K_iK_j=O(K_iK_j)$ is odd.
The group $Q$ is even: this is $\mathscr F$-balancedness if $r=2$, and a third
marked component is contained in $Q$ if $r\geq3$.
Choose $S\in\Syl_2(N_0)$ containing $EF$ and then choose
\[
 z_0\in\Omega_1(Z(S)\cap Q)^\#,
 \qquad B=E\times\langle z_0\rangle.
\]
The normal subgroup $S\cap Q$ is nontrivial, so this choice exists.
Since $z_0\notin K_iK_j$, the group $B$ has rank three,
$B\cap K_j=E$, and $B\leq C_{Q_i}(F)$. Moreover $B$ centralizes
$S\cap K_m$ for every $m\ne j$: distinct component factors
commute inside $S$, since their commutators lie in $O(N)\cap S=1$.
These are the admissible pairs used below.

Write $O_t=O(C_G(t))$ in this section. Define
\begin{equation}\label{eq:theta}
 \theta_V(b)=[O(C_b),V]\bigl(O(C_b)\cap O(C_V)\bigr),\qquad
 W(B,V)=\langle\theta_V(b):b\in B^\#\rangle.
\end{equation}
For commuting elementary abelian $2$-subgroups $B,V$, we use the same formula to define $W(B,V)$, even when $B$ has rank less than three.

A \dfn{solvable $B$-signalizer functor} is a family $(\theta(b))_{b\in B^\#}$ of $B$-invariant solvable odd-order subgroups $\theta(b)\leq C_G(b)$ such that
\[\theta(b)\cap C_G(a)\leq\theta(a)\]
for all $a,b\in B^\#$. Goldschmidt's $2$-signalizer functor theorem \cite{Goldschmidt} states that, if $m_2(B)\geq3$, then $W=\langle\theta(b):b\in B^\#\rangle$ has odd order and $C_W(b)=\theta(b)$ for every $b\in B^\#$.

To apply Goldschmidt's theorem, we must establish compatibility
on intersections of centralizers. The marked components provide
the required control of the local layers.

\begin{proposition}[Signalizer balance]\label{prop:signalizer-balance}
For every family $\mathscr S$ satisfying \cref{lp:prop:IT}, form the marked family $\mathscr F$ as above. For every admissible pair $(B,V)$ in an $\mathscr F$-balanced subgroup with the maximum possible number of marked components, for all $a,b\in B^\#$, we have
\[\theta_V(b)\cap C_G(a)\leq\theta_V(a).\]
\end{proposition}

\begin{proof}
An odd-order normal subgroup of $H$ centralizes $E(H)$.
If $U\leq H$ is a $2$-group, then $O(C_H(U))$ also centralizes
$O_2(H)$: it centralizes $C_{O_2(H)}(U)$, so Thompson's
$A\times B$-lemma \cite[Theorem~1]{KessarLinckelmann} applies.
When $O(H)=1$, an odd-order subgroup centralizing $F^*(H)$ is
trivial, by $C_H(F^*(H))\leq Z(F^*(H))$.

We claim that, for every $v\in V^\#$, the image of $V$ centralizes
$E(C_v/O_v)$. Transport $K_j$ at $v$ using \cref{lem:ST}, and call
the resulting $2$-component of $C_v$ $J$. The odd order of
$C_{K_j}(v)/(K_j)_v$ gives $E\leq(K_j)_v\leq J$.
The group $V$ normalizes $(K_j)_v$ and acts trivially modulo its odd
core. The normal-closure equality in \eqref{eq:ST} shows that $V$
normalizes $J$, and $J=O(J)(K_j)_v$ then shows that it centralizes
the image of $J$ in $C_v/O_v$.

Let $R\ne J$ be another $2$-component of $C_v$, and choose
$e\in E^\#$. Distinct component images commute, so
$e\in\CC_G(R)$. By \cref{lp:lem:fixed-layer}, the group
$D=R_e$ covers $R/O(R)$ and is a $2$-component of
$C=C_e\cap C_v$. By $L_{2'}$-balance, $D\leq\Ltwo(C_e)$.
Transporting $K_i$ at $e$ gives a marked $2$-component $I$ of $C_e$
containing $V$. Work for the moment modulo $O_e$, using bars for
images. The centerless simple component $\bar I\cong T$ is a direct
factor of $E(C_e/O_e)$. The projection of $\bar D$ onto $\bar I$ is
perfect and lies in $C_{\bar I}(\bar v)$, which is solvable by
\cref{lem:small-top-facts}. This projection is trivial. All other
components commute with $\bar I$, so $[D,V]\leq O_e$.

Now $V$ normalizes $C$, and $[D,V]\leq O_e\cap C\leq O(C)$.
The component correspondence in $C/O(C)$ therefore shows that $V$
normalizes the canonical perfect lift $D$. Consequently
$[D,V]\leq D\cap O_e\leq O(D)$. The fixed-layer lemma gives
$O(D)=D\cap O(R)\leq O_v$. Since $D$ covers $R/O(R)$, the image
of $V$ centralizes the image of $R$ in $C_v/O_v$. This proves the claim.

Fix $b\in B^\#$ and $v\in V^\#$, and now put $H=C_v/O_v$, again
using bars for images. Odd-kernel fixed-point lifting shows that
the image $\bar X$ of $X=O_b\cap C_v$ is an odd-order normal
subgroup of $C_H(\bar b)$. Thus, $\bar X$ centralizes $O_2(H)$.
The group $V$ normalizes $X$ and, by the claim, $\bar V$ centralizes
$E(H)$. Since $C_H(E(H))$ is normal in $H$, the odd-order group
$[\bar X,\bar V]$ centralizes both $E(H)$ and $O_2(H)$ and is
therefore trivial.

Similarly, the image of $O(C_V)$ is an odd-order normal subgroup of
$C_H(\bar V)$. Every component of $H$ is a component of
$C_H(\bar V)$, because $\bar V$ centralizes $E(H)$. The observations
at the start of the proof show that this image centralizes both
$E(H)$ and $O_2(H)$, so it too is trivial. We have proved
\begin{equation}\label{eq:signalizer-pump}
 [O_b\cap C_v,V]\leq O_v,\qquad O(C_V)\leq O_v.
\end{equation}

Put $P=[O_b,V]$. Since $P\unlhd O_b$, the product $\theta_V(b)$ is
an odd-order subgroup. We have $P=[P,V]$, and Goldschmidt's coprime-action
lemma \cite[Lemma~2.3]{Foote} gives
\[
 C_P(V)=\left\langle C_{[C_P(w),V]}(V):w\in V^\#\right\rangle.
\]
By \eqref{eq:signalizer-pump}, each group $[C_P(w),V]$ lies in
$O_w$, so its $V$-centralizer lies in
$O_w\cap C_V\leq O(C_V)$. Thus, $C_P(V)\leq O(C_V)$.
Coprime action and \eqref{eq:signalizer-pump} now give
\[
 C_P(v)=[C_P(v),V]C_P(V)\leq O_v.
\]
The second factor of $\theta_V(b)=P(O_b\cap O(C_V))$ centralizes
$V$. Hence $C_{\theta_V(b)}(v)\leq O_b\cap O_v$.
Conversely, factor the odd-order $V$-invariant group $O_b\cap O_v$
under $V$. Its commutators with $V$ lie in $P$, and its
$V$-centralizer lies in $O_b\cap O(C_V)$. This proves
\begin{equation}\label{eq:signalizer-fixed-points}
 C_{\theta_V(b)}(v)=O_b\cap O_v.
\end{equation}

Let $a,b\in B^\#$ and $v\in V^\#$. We next show that
\begin{equation}\label{eq:signalizer-intersection}
 O_b\cap O_v\cap C_a\leq O_a.
\end{equation}
This time work in $H=C_a/O_a$, with bars denoting images. Transport
$K_i$ at $a$ to a marked $2$-component $I$ of $C_a$.
As before, $V\leq I$. Since $b$ centralizes $a$ and acts trivially
on $K_i/O(K_i)$, it centralizes $\bar I$.
The images of $O_b\cap C_a$ and $O_v\cap C_a$ are odd-order normal
subgroups of $C_H(\bar b)$ and $C_H(\bar v)$, respectively.
The first centralizes $\bar I$, which is a component of
$C_H(\bar b)$. The second centralizes $O_2(H)$ and every component
of $H$ other than $\bar I$, since those components commute with
$\bar v\in\bar I$. Thus, the image of $O_b\cap O_v\cap C_a$
centralizes $F^*(H)$ and is trivial. This proves
\eqref{eq:signalizer-intersection}.

Finally, $X=\theta_V(b)\cap C_a$ has odd order and is normalized by
$V$. Equations \eqref{eq:signalizer-fixed-points} and
\eqref{eq:signalizer-intersection} give
\[
 C_X(v)=O_b\cap O_v\cap C_a\leq O_a\cap O_v\leq\theta_V(a)
\]
for every $v\in V^\#$. Fourgroup generation yields
$X=\langle C_X(v):v\in V^\#\rangle\leq\theta_V(a)$, as required.
\end{proof}

Goldschmidt's theorem now assembles these subgroups into an
odd-order group and recovers them as the centralizers of its involutions.

\begin{lemma}\label{lem:signalizer-completion}
For every admissible pair $(B,V)$, the group $W(B,V)$ has odd order, and for all $b\in B^\# $, we have
\[C_{W(B,V)}(b)=\theta_V(b).\]
\end{lemma}

\begin{proof}
Since $[O(C_b),V]\unlhd O(C_b)$, each $\theta_V(b)$ is an
odd-order subgroup of $C_b$, hence solvable. The group $B$ normalizes
both defining factors. Proposition~\ref{prop:signalizer-balance}
therefore makes $\theta_V$ a solvable $B$-signalizer functor.
Since $m_2(B)=3$, Goldschmidt's theorem \cite{Goldschmidt} applies.
\end{proof}

\subsection{The fourgroup calculation}

The signalizer argument requires freedom to change the acting
subgroups. We begin with a marked component: each involution of
an acting fourgroup gives the same theta subgroup as the whole
fourgroup.

\begin{lemma}
\label{lp:lem:theta-marked-bound}
Let $K$ be marked, let $A\leq\CC_G(K)$ be a fourgroup, and let
$f\in\Inv(K)$ centralize $A$. Put $O_t=O(C_G(t))$. Then, for every
$u\in A^\#$,
\[
\theta_A(f)\cap C_G(u)\leq O_u,
 \qquad \theta_A(f)=\theta_{\langle u\rangle}(f).
\]
\end{lemma}

\begin{proof}
Let $J_u$ be the containing component supplied by \cref{lem:ST} for
$K_u=C_K(u)^{(\infty)}$. Since $C_K(u)/K_u$ is odd, $f\in K_u$.
The group $A$ normalizes $K_u$ and acts trivially on its odd-core
quotient. Since $J_u=O(J_u)K_u$, the image of $A$ centralizes the
component image of $J_u$ in $C_G(u)/O_u$. Canonical component lifting
therefore gives normalization of $J_u$ by $A$ as well.
Every other component of this quotient is centralized by $f$.

Put $X=O_f\cap C_G(u)$ and $H=C_G(u)/O_u$.
The image of $X$ is an odd-order normal subgroup of $C_H(\bar f)$,
where bars denote images in $H$. By
\cite[Lemma~2.1(iii)]{Foote}, it normalizes every component and
centralizes those other than $\bar J_u$. It also centralizes
$O_2(H)$, by the $A\times B$-argument in the proof of
\cref{prop:signalizer-balance}. Since $\bar A$ centralizes
$\bar J_u$, the commutator $[\bar X,\bar A]$ centralizes
$F^*(H)$ and is trivial. Thus,
\begin{equation}\label{lp:eq:theta-marked-pump}
 [O_f\cap C_G(u),A]\leq O_u.
\end{equation}
We also have
\begin{equation}\label{lp:eq:theta-marked-intersection}
 O_f\cap O(C_G(A))\cap C_G(u)\leq O_u.
\end{equation}
Indeed, $\bar J_u$ is a component of $C_H(\bar A)$, so the
image of $O(C_G(A))$ centralizes it. The image of $O_f\cap C_G(u)$
centralizes the other components and $O_2(H)$, as above.

Set $P=[O_f,A]$. Coprime action gives $P=[P,A]$. Goldschmidt's
coprime lemma \cite[Lemma~2.3]{Foote} gives
\[
 C_P(A)=\left\langle C_P(A)\cap[C_P(U),A]:
                     U\text{ a line of }A\right\rangle.
\]
For $U=\langle w\rangle$, equation~\eqref{lp:eq:theta-marked-pump}
puts $[C_P(U),A]$ in $O_w$. Its $A$-fixed part lies in
$O_w\cap C_G(A)\leq O(C_G(A))$. Thus,
$C_P(A)\leq O(C_G(A))$.
Now $Z=C_P(u)$ satisfies $Z=[Z,A]C_Z(A)$.
Equation~\eqref{lp:eq:theta-marked-pump} handles the first factor and
\eqref{lp:eq:theta-marked-intersection} handles the second. Hence
$C_P(u)\leq O_u$.
Finally
\[
 \theta_A(f)=P\bigl(O_f\cap O(C_G(A))\bigr)
\]
is a product of odd $A$-invariant subgroups, with the first normal
in the product. Fixed points under $\langle u\rangle$ factor across
this product by coprime fixed-point lifting. Equation
\eqref{lp:eq:theta-marked-intersection} handles the second factor,
proving the first assertion.

Factor $\theta_A(f)$ under $\langle u\rangle$. Its commutator part
lies in $[O_f,u]$ and its fixed part lies in $O_f\cap O_u$.
Thus, $\theta_A(f)\leq\theta_{\langle u\rangle}(f)$.
For the reverse inclusion, let $U\leq A$ and factor the odd $A$-invariant group
$O_f\cap O(C_G(U))$ under $A$. Its commutator part lies in
$[O_f,A]$, and its fixed part lies in
$O_f\cap O(C_G(A))$, because $C_G(A)\leq C_G(U)$.
Thus, $\theta_U(f)\leq\theta_A(f)$.
\end{proof}

Applying this in opposite components makes the
construction symmetric in the two fourgroups.

\begin{lemma}
\label{lp:lem:theta-same-w}
Let $E\leq K_j$ and $F\leq K_i$ be commuting fourgroups, $i\ne j$.
Then we have
\[
 W(E,F)=W(F,E).
\]
If the original admissible rank-three group $B$ contains $E$, both
groups are equal to the original $W(B,F)$.
\end{lemma}

\begin{proof}
Apply \cref{lp:lem:theta-marked-bound} to $K_j,A=F,f=e$ and
to $K_i,A=E,f=v$. For $e\in E^\#$ and $v\in F^\#$ it gives
\[
 C_{\theta_F(e)}(v)=O_e\cap O_v
                   =C_{\theta_E(v)}(e).
\]
The reverse containments here follow from
$\theta_{\langle v\rangle}(e)\leq\theta_F(e)$ and its swapped
version. Fourgroup generation of each individual odd theta group gives
\[
 \theta_F(e)=\langle O_e\cap O_v:v\in F^\#\rangle,
 \qquad
 \theta_E(v)=\langle O_v\cap O_e:e\in E^\#\rangle.
\]
Taking joins proves the equality.

For the last assertion, the cross-balance estimate from the original
rank-three construction gives
\[
 C_{\theta_F(b)}(e)\leq\theta_F(e)
\]
for $b\in B^\#$ and $e\in E^\#$.
Fourgroup generation of the odd $E$-invariant group
$\theta_F(b)$ therefore puts it in $W(E,F)$. The opposite containment
is immediate.
\end{proof}

This symmetry places odd-order subgroups normalized by both
fourgroups, including the relevant odd cores, inside $N_G(W)$.

\begin{lemma}
\label{lp:lem:marked-all-involution}
Retain the $E,F,W$ above, and put $H=N_G(W)$.
Every odd-order subgroup $X$ normalized by $E$ and $F$ lies in $H$.
Consequently, for every involution $s\in C_G(EF)$, we have
\[
O(C_G(s))\leq H\quad\text{and}\quad O(N)\leq H.
\]
\end{lemma}

\begin{proof}
Restriction of the acting fourgroup in \cref{lp:lem:theta-marked-bound} and
\cref{lp:lem:theta-same-w} give
\begin{equation}\label{lp:eq:theta-cross-centralizers}
C_G(E)\cap C_G(v)\leq H\quad\text{and}\quad C_G(F)\cap C_G(e)\leq H
\end{equation}
for all $v\in F^\#$ and $e\in E^\#$.
For example $W=W(E,\langle v\rangle)$, whose defining terms are
preserved by every element centralizing $E$ and $v$.

For $e\in E^\#$, the component supplied by \cref{lem:ST} of $(K_i)_e$ gives a
centerless simple component $S_e$ of $C_G(e)/O_e$ containing the
image of $F$ and centralized by the image of $E$. The containment
uses the odd quotient $C_{K_i}(e)/(K_i)_e$; the kernel action uses
the fixed-point and containing component argument at the start of
\cref{lp:lem:theta-marked-bound}.

Double fourgroup generation reduces $X\leq H$ to
$Y=C_X(\langle e,v\rangle)\leq H$, for $e\in E^\#$,
$v\in F^\#$. This $Y$ is odd and still $E,F$-invariant.
Work modulo $O_e$. The image $\bar Y$ normalizes $S_e$.
Indeed, if an odd group is normalized by a noncentral involution $t$
of a component $S$, and $S^y\ne S$, the components $S,S^y$
commute. Then $t^y t^{-1}$ is an element of the odd group of order
at most two, so $t^y=t$. This puts $t$ in
$S\cap S^y\leq Z(S)$, a contradiction. Apply this observation to
a nonidentity element of the image of $F$.

Thus, $[\bar Y,\bar F]\leq S_e$ and
$[[\bar Y,\bar F],\bar E]=1$. Since $E,F$ commute, the
three-subgroups lemma gives
\[
 U=[[Y,E],F]\leq O_e.
\]
Coprime action gives $U=[U,F]$, so
$U\leq[O_e,F]\leq W\leq H$. Now factor twice:
\[
 Y=C_Y(E)[Y,E],\qquad
 [Y,E]=C_{[Y,E]}(F)\,U.
\]
The two fixed factors belong to the two centralizers in
\eqref{lp:eq:theta-cross-centralizers}; the third factor is in $W$.
Hence $Y\leq H$, proving $X\leq H$.
For any involution $s$ centralizing $EF$, its odd centralizer core
is $E,F$-invariant. The same is true of $O(N)$. This proves the
last assertions, including involutions outside $N_0$.
\end{proof}

If $W=W(B,V)\ne1$, its odd order and simplicity of $G$ give
$H=N_G(W)<G$. Put $E_0=EF=B_0V$. By \cref{lp:lem:marked-all-involution} and the definition of $W$, we have
\[C_G(E_0)\leq H,\qquad O(N)\leq H,\qquad O(C_G(x))\leq H\]
for every involution $x\in C_G(E_0)$.

\subsection{The normalizer of the signalizer subgroup}

If $W$ is nontrivial, its normalizer $H$ is proper. The central
claim is that $W=O(H)$ and that this odd core can be recovered
from other pairs of subgroups in the marked components of $H$.
The necessary component containments are proved along the way.

\begin{lemma}[Recovery of the odd core]\label{lp:lem:signalizer}
If $W(B,V)\ne1$ and
$H=N_G(W(B,V))$, then
\begin{equation}\label{lp:eq:signalizer-layer}
N_0\leq H\quad\text{and}\quad L_x\leq H
\end{equation}
for every $x\in\Inv(K_i)$ and every $1\leq i\leq r$. Moreover, we have
\begin{equation}\label{eq:recovery}
W(B,V)=O(H)\quad\text{and}\quad D(H)=O(D(H))D(N).
\end{equation}
For every fourgroup $B^*$ in one marked factor of $H$ and every nontrivial elementary
abelian subgroup $V^*$ in a different marked factor of $H$ centralizing $B^*$,
\begin{equation}\label{eq:general-recovery}
 O(H)=\left\langle
 [O(C_b),V^*]\bigl(O(C_b)\cap O(C_{V^*})\bigr):
 b\in(B^*)^\#\right\rangle.
\end{equation}
In particular, $V^*$ is allowed to have order two.
\end{lemma}

\begin{proof}
\emph{Putting the original $N_0$ in $H$.}
Write $E=B_0\leq K_j$ and $F=V\leq K_i$, and retain the
original $W=W(B,V)$ and $H=N_G(W)$. By \cref{lp:lem:theta-same-w,lp:lem:marked-all-involution}, we have
\begin{equation}\label{lp:eq:signalizer-original-local}
\begin{gathered}
W=W(E,F)=W(F,E),\qquad O(N)\leq H,\qquad O(C_G(t))\leq H,\\
C_G(E,v)\leq H\quad\text{and}\quad C_G(F,e)\leq H
\end{gathered}
\end{equation}
for all $t\in\Inv(C_G(EF))$, $v\in F^\#$, and $e\in E^\#$.

Put $Q=\CC_{N_0}(K_iK_j)$. The image of $N_0$ modulo
$O(N)$ is the generalized Fitting subgroup of $N/O(N)$.
The two selected marked factors have centerless simple images and
are normal in this generalized Fitting subgroup. Hence $Q$ is
normal in $N_0$ and $Q\cap K_iK_j=O(K_iK_j)$ is odd.
Moreover $Q$ is even: if $r=2$, this is $\mathscr F$-balancedness; if $r\geq3$,
$Q$ contains a third marked component.

Choose $S\in\Syl_2(N_0)$ containing $EF$. The nontrivial normal
subgroup $S\cap Q$ of $S$ meets $Z(S)$ nontrivially, so choose
$z\in\Omega_1(Z(S)\cap Q)^\#$.
Thus, $z\notin K_iK_j$, and $E\langle z\rangle$ is an admissible
rank-three group with the same original $W$. More relevantly,
$E\langle z\rangle$ centralizes the full Sylow subgroup
$S\cap K_m$ for every $m\ne j$: $z$ is central in $S$, and
the commutators of $E\leq K_j\cap S$ with $K_m\cap S$ lie in
$O(N)\cap S=1$.
Furthermore,
$\langle e,z\rangle$ and $\langle v,z\rangle$ are actual
fourgroups in the appropriate opposite action kernels, for
$e\in E^\#$ and $v\in F^\#$. Every acting subgroup in these groups
normalizes the marked factor and acts trivially modulo its
odd core. \cref{lp:lem:theta-marked-bound} therefore gives
\[
 \theta_E(v)=\theta_{\langle e\rangle}(v)
 =\theta_{\langle e,z\rangle}(v)
 =\theta_{\langle z\rangle}(v),
\]
and the analogous equality $\theta_F(e)=\theta_{\langle z\rangle}(e)$.
Consequently
\[
W=W(E,\langle z\rangle)=W(F,\langle z\rangle).
\]
In particular $C_G(Ez),C_G(Fz)\leq H$. Odd-kernel fixed-point
lifting on the components now gives
\[
 K_i=O(K_i)C_{K_i}(Ez)\leq H,
 \qquad
 K_j=O(K_j)C_{K_j}(Fz)\leq H.
\]
The remaining generalized-Fitting factors of $N/O(N)$ centralize
the image of $EF$. Their full inverse image in $N_0$ is therefore
contained in $O(N)C_{N_0}(EF)$ by odd-kernel fixed-point lifting,
and is contained in $H$ by \eqref{lp:eq:signalizer-original-local}.
Together with $K_i,K_j\leq H$, this proves $N_0\leq H$.

\smallskip
\noindent
\emph{Pure-involution local containment.}
We record explicitly why the containment extends to every pure
involution, not just the original $E,F$.
First use the following elementary observation. Suppose $t\in H$
is an involution, $O_t=O(C_G(t))\leq H$, and an actual
$2$-component $J$ of $C_G(t)$ lies in $H$ and contains a fourgroup
$A$ such that $C_G(t,A)\leq H$. Then
\begin{equation}\label{lp:eq:signalizer-local-fstar}
 O_{2',2}(C_G(t))L_t\leq H.
\end{equation}
Indeed every other $2$-component $M$ has image centralized
by $A$ in $C_G(t)/O_t$. Canonical lifting gives actual
normalization, and odd-kernel fixed-point lifting gives
\[
 M=O(M)C_M(A)\leq O_tC_G(t,A)\leq H.
\]
The identical argument for $O_{2',2}(C_G(t))$, whose quotient
by $O_t$ centralizes the component image of $J$, proves
\eqref{lp:eq:signalizer-local-fstar}.

For $t=e\in E^\#$, use the component supplied by \cref{lem:ST} of $(K_i)_e$,
which contains $F$ and lies in $H$, since $K_i,O_e\leq H$.
For $t=v\in F^\#$ interchange the roles. Thus,
\eqref{lp:eq:signalizer-local-fstar} holds for all involutions in
$E$ and $F$.
By \cref{lem:small-top-facts}, the group $T$ has one conjugacy class of involutions.
Odd-kernel complement conjugacy gives the same assertion in each
$K_m$. Since $K_i,K_j\leq H$, conjugating by these groups
proves \eqref{lp:eq:signalizer-local-fstar}, and $O_t\leq H$,
for every involution in $K_i$ or $K_j$.

Now let $t\in\Inv(K_m)$ with $m\notin\{i,j\}$.
The group $EF$ acts trivially on $K_m/O(K_m)$.
Fixed-point lifting, followed by conjugacy of involution lifts
over the odd kernel, allows conjugation of $t$ by an element of
$O(K_m)\leq H$ so that $[t,EF]=1$.
Then $O_t\leq H$ by \eqref{lp:eq:signalizer-original-local}.
For $e\in E^\#$, the group $\langle e,t\rangle$ is a
fourgroup in $\CC_G(K_i)$ centralizing $F$. \cref{lp:lem:theta-marked-bound} gives
\[
 \theta_E(v)=\theta_{\langle e\rangle}(v)
 =\theta_{\langle e,t\rangle}(v)
=\theta_{\langle t\rangle}(v)
\]
for all $v\in F^\#$.
Thus, $W=W(F,\langle t\rangle)$ and $C_G(t,F)\leq H$.
The component supplied by \cref{lem:ST} of $(K_i)_t$ lies in $H$ and contains $F$.
The preceding observation proves \eqref{lp:eq:signalizer-local-fstar}.
Undoing the conjugation covers the original $t$. We have proved
\begin{equation}\label{eq:local-containment}
O(C_G(t))\leq H\quad\text{and}\quad O_{2',2}(C_G(t))L_t\leq H
\end{equation}
for every $t\in\Inv(K_m)$ and every $1\leq m\leq r$.

\smallskip\noindent
\emph{Recovering the odd core.}
Put $R=O(H)$. For a pure involution $t$, the odd group $C_R(t)$
is normal in $C_H(t)$. By \eqref{eq:local-containment}, every
component and the $O_{2',2}$-subgroup of $C_G(t)$ lie
in $H$. Intersecting the component subnormal chains with
$C_H(t)$ therefore shows that the image of $C_R(t)$ centralizes
every component of $C_G(t)/O(C_G(t))$. It also centralizes the
normal $2$-core of that quotient. Self-centralization of the
generalized Fitting subgroup gives
\begin{equation}\label{lp:eq:signalizer-pure-fixed-core}
C_R(t)\leq O(C_G(t))
\end{equation}
for every $t\in\Inv(K_m)$ and every $1\leq m\leq r$.
For any $v\in F^\#$ this implies
\[
 C_R(F)\leq O_v\cap C_G(F)\leq O(C_G(F)).
\]
Hence, for $e\in E^\#$, coprime factorization gives
\[
 C_R(e)=[C_R(e),F]C_R(e,F)
 \leq[O_e,F]\bigl(O_e\cap O(C_G(F))\bigr)
 =\theta_F(e).
\]
Conversely $\theta_F(e)\leq W\leq R$ and this group centralizes
$e$, so equality holds. Fourgroup generation under $E$ proves
\[
 R=\langle C_R(e):e\in E^\#\rangle=W(E,F)=W.
\]

\smallskip\noindent
\emph{The marked components of $H$.}
\cref{lp:lem:balanced-inheritance} applies to $N_0\leq H<G$.
It places each marked factor of $N$ in a marked factor of $H$, with
distinct factors remaining distinct, and proves $H$ $\mathscr F$-balanced.
Maximality of $r(N)$ permits no additional marked factors. If $K'_i$ is the factor of $D(H)$ containing $K_i$, both quotients $K_i/O(K_i)$ and $K'_i/O(K'_i)$ are isomorphic to $T$. Since $K_i\cap O(K'_i)\leq O(K_i)$, comparison of orders gives $K'_i=O(K'_i)K_i$. Multiplying these equalities gives
\[
 D(H)=O(D(H))D(N).
\]
This proves \eqref{eq:recovery}. For the rest of this proof, use $K_1,\ldots,K_r$ for the marked components of $H$, retaining $N$ for the original subgroup.

\smallskip\noindent
\emph{The general core-recovery identity.}
After $\mathscr F$-balanced inheritance and the maximal choice give
$D(H)=O(D(H))D(N)$, every pure involution in an enlarged marked
factor is conjugate by its odd core into its original factor.
The conjugating element belongs to $H$, so
\eqref{eq:local-containment} and
\eqref{lp:eq:signalizer-pure-fixed-core} remain valid for the enlarged
factors.
Let $B^*\leq K_m$ be a fourgroup and let
$1\ne V^*\leq C_{K_n}(B^*)$ be elementary abelian, with $m\ne n$.
The first containment in the core-recovery calculation of
\cite[Lemma~3.11]{Solomon} is
$\theta_{V^*}(b)\leq R$ for every $b\in(B^*)^\#$.
Here is its actual-component justification. The group $O_b$ lies
in $H$ and has odd normal image in
$C_{H/R}(bR)$: it is normal in $C_H(b)$, and odd-kernel
centralizer lifting makes $C_H(b)\to C_{H/R}(bR)$ surjective.
It therefore centralizes all generalized-Fitting
factors of $H/R$ except possibly the marked component containing
$bR$. In particular $[O_b,V^*]\leq R$.
The component supplied by \cref{lem:ST} of $(K_m)_{V^*}$ lies in $L_v\leq H$ for
$v\in(V^*)^\#$, by $L_{2\prime}$-balance. Its image in $H/R$ is precisely
the marked component containing $bR$: $(K_m)_{V^*}$ covers that component, and a perfect odd-by-$T$ image containing this actual
component equals it. Its odd core therefore lies in $R$.
The odd group $O(C_G(V^*))$ centralizes this containing component modulo its odd
core. Consequently $O_b\cap O(C_G(V^*))$ also centralizes the
remaining marked component image. Self-centralization of
$F^*(H/R)$ gives
$O_b\cap O(C_G(V^*))\leq R$, as required.

Conversely, \eqref{lp:eq:signalizer-pure-fixed-core} gives
$C_R(b)\leq O_b$ and
$C_R(V^*)\leq O(C_G(V^*))$: for the latter, intersect
$O(C_G(v))$ with $C_G(V^*)$ for any $v\in(V^*)^\#$.
Coprime factorization under $V^*$ now gives
\[
 C_R(b)=[C_R(b),V^*]C_R(b,V^*)\leq\theta_{V^*}(b).
\]
Thus, $C_R(b)=\theta_{V^*}(b)$, and fourgroup generation under
$B^*$ proves \eqref{eq:general-recovery}.
The group $V^*$ may have order two throughout this argument.
\end{proof}

The recovery formula forces $N_G(W)$ to contain all the
pure-involution centralizers required by the embedding lemma.
A nontrivial $W$ would therefore give a contradiction.

\begin{lemma}[Vanishing of the signalizer]\label{lp:lem:vanishing}
Every admissible pair $(B,V)$ in \eqref{eq:theta} satisfies
$W(B,V)=1$.
\end{lemma}

\begin{proof}
Suppose $W\ne1$ and use the enlarged $\mathscr F$-balanced subgroup $H$ from
\cref{lp:lem:signalizer}. An element $g\in N_G(D(H))$ permutes the marked components of $H$ and carries each pair in \eqref{eq:general-recovery} to another such pair. Conjugating that equality gives $O(H)^g=O(H)$. Since $H=N_G(O(H))$, we obtain $N_G(D(H))\leq H$. Conversely, $H$ normalizes $D(H)$ by its definition, so $N_G(D(H))=H$.

Let $x$ be a pure involution of $D(H)$ and $g\in C_G(x)$. Choose a
fourgroup in the component of $C_G(x)$ obtained from a different marked factor by \cref{lem:ST}. This
component and its $g$-conjugate lie in $H$, by
\eqref{lp:eq:signalizer-layer}. \cref{lp:lem:absorb} places them in
marked factors of $H$. Neither can lie in the factor containing $x$:
otherwise its image would cover that simple factor while centralizing
the noncentral involution $\bar x$. Apply \eqref{eq:general-recovery}
to the fourgroup and $\langle x\rangle$, and to their $g$-conjugates.
This gives $O(H)^g=O(H)$ and hence $g\in H$.
Thus, $H$ satisfies \cref{lp:lem:embedding}, a contradiction.

\end{proof}

\section{Excluding Interchanged Components}
\label{lp:sec:normalizer}

We complete the exclusion argument using Solomon's signalizer
method and his application of Aschbacher's embedding criterion
\cite{Solomon}, developed in the preceding sections. Vanishing of the signalizer first makes the
selected $2$-components ordinary: their odd cores are central,
so they are quasisimple. This permits the exact normalizer
comparisons needed for the final contradiction.

\begin{lemma}\label{lp:lem:semisimple}
The selected layer $D=D(N)$ is semisimple. For every pure involution
$b\in D$, the entire group $\Ltwo(C_G(b))$ is semisimple, and each
opposite factor of $D$ is an ordinary component of $C_G(b)$.
\end{lemma}

\begin{proof}
Fix distinct indices $i,j$, take a fourgroup $B_0\leq K_j$, and choose
a fourgroup $V\leq(K_i)_{B_0}$. Extend $B_0$ to the admissible rank-three group
$B=B_0\times\langle z_0\rangle$ using the pair-kernel and central
Sylow construction at the start of \cref{sec:solomon}.
It applies to every pair of distinct marked factors, for $r=2$
as well as $r\geq3$, and preserves the commuting fourgroups.

For $b\in B_0^\#$, vanishing says that $O(C_b)$ centralizes $V$.
Let $J_b$ be the unique containing component of $(K_i)_{\langle b\rangle}$.
The normal subgroup $C_{J_b}(O(C_b))$ contains $V$, so its image is
a nontrivial normal subgroup of $J_b/O(J_b)\cong T$.
It covers this quotient; its quotient in the perfect group $J_b$ is
odd, hence trivial. Thus, $[O(C_b),J_b]=1$, in particular
$O(J_b)\leq Z(J_b)$. Perfection and
$J_b=O(J_b)(K_i)_{\langle b\rangle}$ give
$J_b=(K_i)_{\langle b\rangle}$, which is quasisimple.

The fourgroup $B_0$ acts trivially on each $(K_i)_b$
modulo its center. To see that it centralizes $(K_i)_b$,
put $Q=(K_i)_b$ and take $a\in B_0$. Since
$[Q,a]\leq Z(Q)$, the map
\[
 Q\longrightarrow Z(Q),\qquad x\longmapsto x^{-1}x^a
\]
is a homomorphism. The group $Q$ is perfect, so every
homomorphism from $Q$ to an abelian group is trivial.
Thus, $a$ centralizes $Q$, as required. Put $R=C_{K_i}(B_0)$. For every $b\in B_0^\#$,
the perfect subgroup $(K_i)_b$ lies in $R$, so
$(K_i)_b\leq R^{(\infty)}$. Conversely,
$R\leq C_{K_i}(b)$ implies
\[
 R^{(\infty)}
 \leq C_{K_i}(b)^{(\infty)}
 =(K_i)_b.
\]
Thus, all the groups $(K_i)_b$ coincide with
$R^{(\infty)}$; denote this common subgroup by $P$.
Each $C_{O(K_i)}(b)$ normalizes $P$, and these centralizers generate
$O(K_i)$. Hence $P\unlhd K_i$. Since $K_i=O(K_i)P$, the quotient $K_i/P$ is a
quotient of the odd-order group $O(K_i)$ and is
therefore solvable by the odd-order theorem.
It is also perfect, being a quotient of the perfect
group $K_i$. A solvable perfect group is trivial,
so $K_i=P$. Thus, all the $K_i$ are ordinary components.

Vanishing also gives, for pure involutions $b\in K_i$, $v\in K_j$,
\begin{equation}\label{lp:eq:opposite-cores}
 [O(C_b),K_j]=1,\qquad O(C_b)\cap O(C_v)=1.
\end{equation}
For the first assertion, vary the fourgroups in $K_j$; their
involutions generate $K_j$. For the second, take a fourgroup
$V\leq K_j$ containing $v$. The intersection in question centralizes
$V$, and $O(C_v)\cap C_V\leq O(C_V)$. It is therefore killed by
$\theta_V(b)=1$. The first assertion and the single-component identity
show that the containing component of $K_j$ in $C_b$ is just $K_j$: its extra odd
kernel centralizes the perfect subgroup covering its quotient.

Write
\[
 L_b=K_jR_b,\qquad L_v=K_iR_v,
\]
where $R_b,R_v$ are the products of the other $2$-components. The
ordinary component $K_j$ centralizes $R_b$, so $R_b\leq C_v$.
Intersecting subnormal chains puts its factors in $C_b\cap C_v$;
$L_{2\prime}$-balance inside $C_v$, with acting subgroup $b$, gives $R_b\leq L_v$.
Its image in $K_i/Z(K_i)\cong T$ is a perfect subgroup of the involution centralizer $C_T(\bar b)$, which is solvable by \cref{lem:small-top-facts}, and is therefore trivial.
Perfection removes the remaining central image, so $R_b\leq R_v$.
Symmetry gives equality. Its odd core lies in both $O(C_b)$ and
$O(C_v)$ and is trivial by \eqref{lp:eq:opposite-cores}. Thus, $R_b$ is
semisimple, and so is $L_b$.
\end{proof}

Semisimplicity strengthens the earlier containments to equalities,
giving control of the normalizer of every nonempty product of
selected components.

\begin{lemma}\label{lp:lem:normalizer}
For every nonempty product $D_0$ of components of $D$, put
$H_0=N_G(D_0)$. Then we have
$D(H_0)=D$ and $N_G(D_0)\leq N_G(D).$
\end{lemma}

\begin{proof}
The subgroup $H_0$ is proper, since $1<D_0\leq D<G$ and $G$ is
simple. Also $N_0\leq H_0$: each component and the subgroup $O_{2\prime,2}(N)$ normalize each chosen component of $D$.
\cref{lp:lem:balanced-inheritance} and maximality of $r$ give
only the preliminary equality $D(H_0)=O(D(H_0))D$.

Each factor $A$ of $D_0$ is an ordinary component of $H_0$, since
$D_0\unlhd H_0$. If $K_j$ lies outside $D_0$, let $K'_j$ be the
marked component of $H_0$ containing it. For $b\in\Inv(A)$, the
ordinary component $A$ centralizes $K'_j$, so $K'_j$ is a $2$-component
of $C_{H_0}(b)$. \cref{lp:lem:semisimple} makes $K_j$ an actual
component of $C_G(b)$, and intersection of subnormal chains makes
it a component of $C_{H_0}(b)$. Thus, $K_j\leq K'_j$ are two actual
$2$-components of the same group, so $K_j=K'_j$. The inside factors
were already components, and the maximal number $r$ excludes extra
marked factors. This proves $D(H_0)=D$. Its conjugacy-invariant
definition then implies $H_0\leq N_G(D)$.
\end{proof}

Applied to the pure-involution centralizers, this normalizer
control gives the contradiction to the embedding lemma that
excludes interchanged components.

\begin{theorem}[Exclusion of interchanged components]\label{lp:thm:swap}
Under \cref{hyp:ambient}, a GS-maximal local $2$-component
$Y$ of top $T$ cannot be interchanged with a distinct component by a
commuting involution. More precisely, if $Y$ is a $2$-component of
$C_G(z)$ and $s$ is an involution commuting with $z$, then $Y^s=Y$.
\end{theorem}

\begin{proof}
If a pair of components interchanged by an involution existed, the marked construction and the maximizing
$\mathscr F$-balanced subgroup above would be available. Put $H=N_G(D)$. By
\cref{lp:lem:normalizer}, $H$ is proper and $\mathscr F$-balanced and $D(H)=D$.
For $b\in\Inv(K_i)$, every opposite factor $K_j$ is an actual
ordinary component of $C_G(b)$. Hence its layer normalizes $K_j$,
and \cref{lp:lem:normalizer} gives
\[
 L_b\leq N_G(K_j)\leq H.
\]
Every marked component of $C_G(b)$ therefore lies in $H$ and has
the kernel involution $b$ there. \cref{lp:lem:absorb} puts it in
a marked component of $H$. Both groups are now quasisimple, by
\cref{lp:lem:semisimple}; containment and equality of their simple
tops force equality. Consequently $D(C_G(b))$ is a nonempty product
of components of $D$. It is normalized by $C_G(b)$, so
\[
 C_G(b)\leq N_G(D(C_G(b)))\leq H.
\]
The last containment is \cref{lp:lem:normalizer}. Thus, $H$ meets
all the hypotheses of \cref{lp:lem:embedding}, a contradiction.
\end{proof}
\subsection{Proof of the comparison theorem}
\label{lp:sec:completion}

A GS-maximal component admits no outgoing mirror step. Combining
this exclusion with closure under GS correspondences and conjugacy
proves preservation for the components reached from the GS-maximal
predecessors constructed in \cref{lp:lem:optimized}.

\begin{proof}[Proof of \cref{thm:P1}]
Let $\mathscr M$ be the family of all GS-maximal local
$2$-components of top $T$. Every member belongs to $\mathcal F_T$, and
\cref{lp:lem:small-cover} gives its quotient by its odd core as
$T$. The family $\mathscr M$ is closed under conjugacy. It is also
closed under a forward GS correspondence: if $Y$ is GS-maximal
and $Y\longrightarrow_{GS}X$, any forward chain starting at $X$
can be prefixed by this edge, so every endpoint has top $T$ and
$X$ is itself GS-maximal.

No mirror step starts at a member of $\mathscr M$. Such a step
would have commuting witnesses $z,s$ with $Y$ a $2$-component of
$C_G(z)$ and $Y^s\ne Y$, contradicting \cref{lp:thm:swap}.
Thus, $\mathscr M$ is closed under the entire relation
$\rightsquigarrow$, and every member is mirror-maximal.

Take $A\in\mathcal F_T$. \cref{lp:lem:optimized} supplies
$Y\in\mathscr M$ with $Y\rightsquigarrow A$. Closure forces
$A\in\mathscr M$. If also $A\rightsquigarrow J$, the same
closure gives $J\in\mathscr M$, so $\tau(J)\cong T$.
\end{proof}

\section{The Deduction of UGT}
\label{sec:proof}

The deduction of UGT combines Foote's recognition theorem
\cite{Foote} with the reductions of Gilman--Solomon
\cite[\S\S1, 3--4]{GilmanSolomon}, including the recognition result
of Foote and Harris recorded in their Theorem~1.7. The comparison
theorem supplies the passage from pointed maximality to the
maximality required for recognition. We first specify the maximality
and core conditions used in this application.
Call a pair $(x,L)$ \emph{Foote-maximal} if $L$ is a
$2$-component of $C_G(x)$ and every chain of the unpointed relation
generated by \eqref{eq:pointed} preserves $\tau(L)$. In the
unpointed relation the witnessing involution may be chosen anew at
each step. Such a pair is pointed-maximal, since every pointed chain
is also an unpointed chain.

If $m_2(\CC_G(L))=1$, then $(x,L)$ is Foote-maximal: the distinct commuting witnesses of any first step would generate a fourgroup in $\CC_G(L)$.

An \emph{unbalancing triple} $(x,y,L)$ consists of commuting
involutions $x,y\in G$ and a $2$-component $L$ of $C_G(x)$ such that
\[
[L,y]=L=[L,D],\qquad D=O(C_G(y))\cap C_G(x).
\]
These equalities imply that $y$ normalizes $L$ and $x\ne y$.

For a finite group $H$, let $\mathsf C(H)$ denote the following
\emph{hereditary core condition}. For every subgroup $U\le H$,
every pair of commuting involutions $a,b\in U$, and every
$2$-component $Y$ of $C_U(b)$, either $\tau(Y)\cong\PSL_2(q)$
for an odd prime power $q$, or
\[
 \bigl[(O(C_U(a))\cap C_U(b))',Y\bigr]\le O(C_U(b)).
\]
Here $U=H$ is allowed.

Once its rank hypothesis is verified, the comparison theorem
supplies the maximality needed for Foote's recognition theorem.
The alternatives requiring further attention are an action kernel
of $2$-rank one and four explicit exceptional pairs.

\begin{theorem}[Recognition from pointed maximality]\label{thm:pointed-recognition}
\label{prop:Foote}
Let $G$ be nonabelian simple, unbalanced, and $\K$-proper, and
suppose $\mathsf C(G)$ holds. Let $(x,L)$ be pointed-maximal, with
$L/O(L)\cong A_7$ or $\PSL_2(q)$ for an odd prime power $q\ge5$.
Then one of the following holds:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $G$ is of odd Lie type;
\item $m_2(\CC_G(L))=1$;
\item $(G,L/O(L))$ has one of the types
\[
 (A_9,A_5),\quad(A_{10},A_6),\quad(A_{11},A_7),\quad(J_2,A_5).
\]
\end{enumerate}
\end{theorem}

\begin{proof}
Put $T=L/O(L)$, and suppose $G$ is not of odd Lie type.
We use Aschbacher's rank-one recognition result in the form recorded
in \cite[Theorem~1.2, p.~57]{GilmanSolomon}: if $F^*(G)$ is
quasisimple and $J$ is a $2$-component of $C_G(t)$ with
$m_2(J)=1$ and $t\in J$, then unbalancedness of $G$ implies that
$F^*(G)/Z(G)$ is of odd Lie type. Here $F^*(G)=G$ and $Z(G)=1$.
This formulation includes odd-core quotients isomorphic to $2A_7$;
it does not require the quotient to be $\operatorname{SL}_2(q)$.

We first verify the rank hypothesis for the entire family
$\mathcal F_T$ in \cref{hyp:ambient}. By the covering-group facts
\cite[Section~6.1]{GLS3}, recalled before \cref{lp:lem:small-cover}
without any family-rank assumption, an occurrence of type $T$ has
quotient by its odd core either $T$, of $2$-rank two, or its
perfect double cover $\widetilde T$, of $2$-rank one.

Suppose $(z,A)$ is pointed-maximal of type $T$ with $m_2(A)=1$.
We use the rank-one argument in
\cite[proof of Theorem~3.1, pp.~430--431]{Foote}, retaining the
successive witnesses. Choose $a\in\Inv(A)$. Its image is central
in $A/O(A)\cong\widetilde T$, so $a\in\CC_G(A)$.
If $a=z$, then $A$ is a rank-one $2$-component of $C_G(a)$
containing $a$. The rank-one recognition result just stated therefore
gives the excluded odd Lie conclusion.

If $a\ne z$, balance and \cref{lp:lem:gs-foote} give
$(z,A)\longrightarrow_F(a,K)$. Pointed maximality gives
$\tau(K)\cong T$. The fixed layer $D=A_a$ has quotient
$\widetilde T$, and $a\in D$ because $C_A(a)/D$ has odd order.
If $K^z=K$, then $D\le K$ forces $K/O(K)\cong\widetilde T$;
hence $m_2(K)=1$. Since $K$ is a $2$-component of $C_G(a)$
and $a\in K$, the same rank-one recognition result applies.

Suppose $K^z\ne K$, and put $W=\langle K,K^z\rangle$.
Modulo $O(W)$, the factors are interchanged by $z$ and the image
of $D$ is fixed. The perfect residual of this fixed group is $T$
unless both factors are double covers with distinct centers.
Since $D/O(D)\cong\widetilde T$, we obtain
\[
 W/O(W)\cong\widetilde T\times\widetilde T.
\]
Choose a $z$-invariant Sylow $2$-subgroup $Z$ of $Z^*(W)$
containing $a$, by taking a Sylow subgroup in
$Z^*(W)\rtimes\langle z\rangle$ containing $\langle a,z\rangle$.
Then $Z$ is a fourgroup. If $\langle b\rangle=Z\cap K$, the
diagonal description of the fixed group gives $a=bb^z$.
Thus, $a\ne b$, $[a,b]=1$, and $b\in\CC_G(K)$.

Take the next pointed step $(a,K)\longrightarrow_F(b,J)$.
Its source is the preceding target, so $\tau(J)\cong T$.
Both $b\in K_b$ and $b^z\in(K^z)_b$, by the odd-order
fixed-layer quotients. Balance places these subgroups in
$\Ltwo(C_G(b))$. Hence $a=bb^z$ normalizes $J$, and the
correspondence gives $K_b\le J$. It follows that
$J/O(J)\cong\widetilde T$ and $b\in J$. Thus, $J$ is a
rank-one $2$-component of $C_G(b)$ containing $b$, and the same
recognition result again gives the excluded odd Lie conclusion.

Consequently every member of $\mathcal F_T$ has rank two.
Theorem~\ref{thm:P1} makes $L$ mirror-maximal, and
\cref{lp:lem:gs-foote} makes it Foote-maximal. Apply
\cite[Main Theorem, p.~426]{Foote}, whose core hypothesis is
exactly $\mathsf C(G)$. The normal closure of $L$ in
$\Ltwo(G)=G$ is $G$. Foote's first two alternatives are impossible
by simplicity and $|L/O(L)|<|G|$. His fourth gives (ii), since
$x\in\CC_G(L)$; his third gives $G\in\{A_9,A_{10},A_{11},J_2\}$.
In $A_n$ for $9\le n\le11$, the only nonsolvable involution
centralizers have their unique $2$-component $A_{n-4}$ on the
fixed points. For $J_2$, the component has type $A_5$
\cite[Table~1, p.~441]{AschbacherSeitz}. These give (iii).
\end{proof}

Of the four exceptional groups, $A_{11}$ is allowed by UGT;
the other three are excluded by their trivial local odd cores.

\begin{lemma}
\label{lem:small-odd-cores}
If $G\cong A_9$, $A_{10}$, or $J_2$, then $O(C_G(t))=1$
for every involution $t\in G$.
\end{lemma}

\begin{proof}
For $G=A_n$, where $n=9$ or $10$, an involution $t$ has $k=2$
or $4$ transpositions and $f=n-2k$ fixed points. The action on
these orbits gives a homomorphism
\[
 C_{A_n}(t)\longrightarrow S_k\times S_f
\]
with a $2$-group kernel and surjective coordinate projections.
Here $k\in\{2,4\}$ and $f\in\{1,2,5,6\}$, so both symmetric
groups have trivial odd core. Thus, $O(C_{A_n}(t))$ lies in the
$2$-group kernel and is trivial.

For $J_2$, each involution centralizer has a normal $2$-subgroup
with quotient $A_5$ \cite[Table~1, p.~441]{AschbacherSeitz}.
Its odd core therefore lies in that $2$-subgroup and is trivial.
\end{proof}

To obtain a pointed-maximal component from unbalancedness, we use
Gilman--Solomon's reductions. These involve an unbalanced-group
assertion for groups that need not be simple.

For a finite group $H$, write $\mathsf U(H)$ for the following
assertion. If $t\in\Inv(H)$ and $O(C_H(t))\nleq O(H)$, then
$O(C_H(t))$ acts nontrivially on $\tau(J)$ for some $2$-component
$J$ of $H$, where $\tau(J)$ is of odd Lie type, an alternating
group of odd degree, $\PSL_3(4)$, or the Held sporadic group $He$.
This is the general unbalanced-group assertion of
\cite[p.~55]{GilmanSolomon}.

For proper sections, the known groups supply both this assertion
and the restriction on odd-core commutators needed for
$\mathsf C(G)$. We use the known-group calculations recorded by
Gorenstein, Lyons, and Solomon \cite[Theorem~7.7.1]{GLS3}, together
with the reductions of Gilman--Solomon and Foote cited in the proof.

\begin{lemma}\label{lem:known-core-input}
Let $H$ be a $\K$-group. The following are true:
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{item:known-ugc} $\mathsf U(H)$ holds.
\item\label{item:known-core-action}
If $a\in\Inv(H)$ and $Y$ is a $2$-component of $H$ with
$\tau(Y)\not\cong\PSL_2(q)$ for every odd prime power $q$, then
\[
 [O(C_H(a))',Y]\le O(H).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Let $S$ be a nonabelian simple $\K$-group,
$S\le X\le\Aut(S)$, and $a\in\Inv(X)$.
The known-group calculation
\cite[Theorem~7.7.1, pp.~385--388]{GLS3} shows that
$O(C_X(a))\ne1$ forces $S$ to be of odd Lie type, of odd
alternating degree, $\PSL_3(4)$, or $He$. We also use
\begin{equation}\label{eq:known-abelian-core}
 S\not\cong\PSL_2(q)\ (q\text{ odd})
 \quad\Longrightarrow\quad O(C_X(a))\text{ is abelian}.
\end{equation}
The alternating, sporadic, and characteristic-two
cases are given by parts (a)--(c) of that theorem. For odd Lie
type, let $I\le\Aut(S)$ be the inner-diagonal automorphism
group of \cite[Definition~2.5.10]{GLS3}, and use the Lie
components defined in \cite[Definition~4.9.3]{GLS3}.
If $O(C_X(a))=1$, there is nothing to prove.
Otherwise, \cite[Theorem~7.7.1(d)(1)]{GLS3} gives $a\in I$.
Part (d)(2) says that $O(C_X(a))$ centralizes these components.
The automorphism description in \cite[Theorem~2.5.12]{GLS3}
and the centralizer list in Table~4.5.1 then give
$O(C_X(a))\le I$, unless $S\cong\PSL_2(q)$.
In that automorphism description, an odd-order automorphism
with nontrivial field action acts nontrivially on a listed
component \cite[Proposition~4.2.3(b)]{GLS3}. The remaining order-three automorphisms in type
$D_4$ either move the involution class or permute its components.
Since $I/S$ is abelian, $C_{X\cap I}(a)$ is normal in $C_I(a)$.
Its odd core is therefore normal in $C_I(a)$ and contains
$O(C_X(a))$. Thus, $O(C_X(a))\le O(C_I(a))$, which is cyclic
by part (d)(3).
This proves \eqref{eq:known-abelian-core} for every intermediate
$X$, as required.

If (i) fails, choose a $\K$-group $H$ of least order for which it
fails. Its proper sections satisfy $\mathsf U$.
Lemma~3.1 of \cite{GilmanSolomon} gives $F^*(H)=S$ simple.
Thus, $S\in\K$ and $S\le H\le\Aut(S)$. The preceding
known-group calculation gives $\mathsf U(H)$, since a
nontrivial subgroup of $H$ cannot centralize $S$, a contradiction.

For (ii), put $R=O(C_H(a))$ and pass to $H/O(H)$.
The image of $Y$ is quasisimple. If $a$ does not normalize $Y$,
or acts trivially on $Y/O(Y)$, then $R$ acts trivially there
\cite[Lemma~2.1(iii)]{Foote}. Otherwise
\cite[Proposition~5.32(iii), pp.~33--34]{GLS2}, applied with
$P=\langle a\rangle$, gives a quotient $X$ of
$\langle Y,R,a\rangle$ with
\[
 F^*(X)\cong\tau(Y),\qquad
 \bar R\le O(C_X(\bar a)).
\]
The kernel of this quotient centralizes $Y/O(Y)$, and
$\bar a$ is an involution. Equation~\eqref{eq:known-abelian-core}
makes $\bar R$ abelian. Hence $R'$ centralizes $Y/O(Y)$,
which proves (ii).
\end{proof}

The remaining reductions connect unbalancedness to recognition:
one produces a pointed-maximal unbalancing triple, and the other
handles an action kernel of $2$-rank one without requiring such
a triple.

\begin{proposition}[Reductions to recognition]\label{prop:recognition-reductions}
Let $G$ be a nonabelian simple $\K$-proper group that is unbalanced and does not satisfy the conclusion of \cref{thm:UGT}. Then the following statements hold.
\begin{enumerate}[label=\textup{(R\arabic*)},ref=R\arabic*]
\item\label{item:ugt-reduction}
If $G$ has least order among such groups, then $\mathsf C(G)$
holds and there is an unbalancing triple $(x,y,L)$ such that
$L/O(L)\cong A_7$ or $\PSL_2(q)$ with $q\ge5$ odd, and
$(x,L)$ is pointed-maximal.
\item\label{item:rank-one-recognition}
If $x\in\Inv(G)$ and $L$ is a $2$-component of $C_G(x)$ with
$L/O(L)\cong A_7$ or $\PSL_2(q)$ for odd $q\ge5$, and
$m_2(\CC_G(L))=1$, then $G$ is of odd Lie type.
\end{enumerate}
\end{proposition}

\begin{proof}
Every proper section of $G$ is a $\K$-group, so satisfies
$\mathsf U$ by \cref{lem:known-core-input}(i).
The standard-component hypothesis S in
\cite[p.~58]{GilmanSolomon} also holds in every proper section:
whenever such a section has a simple generalized Fitting subgroup,
that subgroup already belongs to $\K$. This verifies both
proper-section hypotheses of their Theorem~1.7.

We prove \ref{item:rank-one-recognition} first.
The rank-one condition makes $(x,L)$ Foote-maximal, as observed
above. Apply \cite[Theorem~1.7]{GilmanSolomon}, the combined
recognition theorem of Foote and Harris. Since $G$ is simple,
$x$ acts on $F^*(G)=G$ by an inner automorphism. Its listed
possibilities therefore give either odd Lie type or
\[
 G\in\{A_9,A_{10},A_{11},J_1,J_2,M_{12},HS\}.
\]
Here $J_1$ and $HS$ are the first Janko and Higman--Sims sporadic
simple groups, respectively.
The sporadic groups in this list have trivial odd cores in all
involution centralizers
\cite[Theorem~7.7.1(b)]{GLS3}; $A_9$ and $A_{10}$ are excluded
by \cref{lem:small-odd-cores}. If $G=A_{11}$, the listed
component is $A_7$ on the fixed points of a double transposition.
The fourgroup on the other four points centralizes it, contrary
to $m_2(\CC_G(L))=1$. This proves
\ref{item:rank-one-recognition}.

For \ref{item:ugt-reduction}, first let $U\le G$ and let $a,b$
be commuting involutions of $U$. Set
\[
 M=C_U(b),\qquad D=O(C_U(a))\cap C_U(b).
\]
Then $D\unlhd C_M(a)$ has odd order, so $D\le O(C_M(a))$.
Since $M\le C_G(b)<G$, part (ii) of
\cref{lem:known-core-input} applied to $M$ gives exactly
$\mathsf C(G)$.

Next, $\mathsf U(G)$ cannot hold. Otherwise $G$ would itself be
one of the groups listed in the definition of $\mathsf U$, and the
known-group calculation
\cite[Theorem~7.7.1]{GLS3}, with an inner involution, would give
the conclusion of UGT. In the alternating case $G=A_n$, the
involution must fix three points and have an even number of
transpositions, so $n\equiv3\pmod4$.
Lemma~1.1 of \cite{GilmanSolomon}
therefore supplies an unbalancing triple. Together with the
proper-section assertion already proved, this makes $G$ a
minimal unbalanced group in the sense of that paper.

We now apply its type reduction and maximal-triple argument
\cite[Theorems~1.2--1.6, Lemma~3.9, and \S4]{GilmanSolomon}.
We spell out the type selection. The first four recognition
results, as used in the first paragraph of \S4, reduce the
quotients of unbalancing components to
\[
 \PSL_2(q)\ (q\text{ odd}),\qquad A_7,\qquad
 \text{covering groups of }\PSL_3(4),\qquad He.
\]
Here the list describes $J/O(J)$ for every unbalancing component
$J$, not merely its simple top. In the $\PSL_2(q)$ and $A_7$
alternatives, the quotient is the simple group itself and contains
a fourgroup; their double covers are not included in these
alternatives. The Held group also contains a fourgroup, as is
visible in its involution centralizers
\cite[Table~1]{AschbacherSeitz}.
For a covering group $Q$ of $\PSL_3(4)$, suppose instead that
$m_2(Q)=1$. A Sylow $2$-subgroup $P$ of $Q$ would then be cyclic
or generalized quaternion. Every quotient of such a group has
$2$-rank at most two. But $P$ maps onto a Sylow $2$-subgroup of
$\PSL_3(4)$, which contains the elementary abelian subgroup of
order $16$ represented by
\[
 \left\{\begin{pmatrix}1&u&v\\0&1&0\\0&0&1\end{pmatrix}
 :u,v\in\mathbf F_4\right\}.
\]
These matrices intersect the scalar subgroup trivially, so their
images still have order $16$, a contradiction. Thus, every quotient
in the list has $2$-rank at least two. Since quotienting by the odd
normal subgroup $O(J)$ preserves $2$-rank, every unbalancing
component $J$ satisfies $m_2(J)\ge2$, as required by
\cite[Lemma~3.9]{GilmanSolomon}.
The proper-subgroup $B$-property required by Lemma~3.9 is
\cref{lp:lem:local-b}. In its maximization argument, use
\cref{lp:lem:rank-increase} for the increase of quotient order
or centralizer rank. This supplies the containment form of
Lemma~3.4 needed there.

If an unbalancing component of one of the last two types occurs,
Theorem~1.6 supplies an unbalancing component with simple top
$\PSL_2(q)$, $q\ge27$: its other conclusion would give
$G\cong\PSL_3(4)$ or $He$, both of which have
$O(C_G(t))=1$ for every $t\in\Inv(G)$.
Apply Lemma~3.9 starting with this component. In its sequence of
unbalancing triples the type remains $\PSL_2(r)$ with $r\ge27$.
Indeed a correspondence into $A_7$, a covering group of
$\PSL_3(4)$, or $He$ cannot have such a source: their involution
centralizers have no component with this simple top. The
centralizer lists are
\cite[\S4.9 and Table~5.3]{GLS3}; for $He$ see also
\cite[Table~1]{AschbacherSeitz}. At a step between groups of
$\PSL_2$ type the quotient order cannot decrease.
If neither of the last two types occurs, start instead with any
unbalancing triple and apply Lemma~3.9 directly.
Thus, in either case we obtain an unbalancing triple
$(x,y,L)$ of $\PSL_2$ or $A_7$ type satisfying the maximality
hypothesis of \cite[Theorem~B]{GilmanSolomon}.

It remains to verify hypothesis~(c) of
\cite[Theorem~B]{GilmanSolomon}: the relevant standard-component
problems in core-free proper sections must have solutions of
\emph{restricted type}, as defined there on p.~59.
Let $H$ be such a section, so $O(H)=1$, and let $J$ be a
component of $C_H(a)$ of one of the specified types, standard
in $H$ in the sense of \cite[p.~56]{GilmanSolomon}.
Put $E=E(H)$ and $X=\langle J^H\rangle$.
By \cref{lp:lem:local-b} and $L$-balance, $J\le E$.
The components of $C_E(a)$ lie in single components of $E$
or diagonally across pairs interchanged by $a$. Thus
$Y=\langle J^E\rangle$ is a component or a central product
of two components of $E$.

Standardness implies that $J\unlhd C_H(b)$ for every
$b\in\Inv(C_H(J))$: if $h\in C_H(b)$, then $b$ centralizes
both $J$ and $J^h$, so $J=J^h$.
If $J\unlhd E$, then $J$ is a component of $H$; distinct
conjugate components commute, so standardness gives $X=J$.
Otherwise $E=Y$: an involution in any component outside $Y$
would force $J\unlhd Y$, hence $J\unlhd E$.
For the same reason $Z(E)$ and $O_2(H)$ contain no involutions.
Since $O(H)=1$, this gives $Z(E)=1$, $O_2(H)=1$, and
$F^*(H)=E=X$. Consequently $X$ is simple or is a direct
product of two simple groups interchanged by $a$. In the latter
case $J$ is diagonal and each factor has the simple type of $J$.
It therefore suffices to consider $X$ simple, with
$X\le H\le\Aut(X)$.

Suppose first that $J/O(J)\cong\PSL_2(q)$, $q$ odd, or $A_7$.
Here $J$ is GS-maximal in $H$. Indeed, in a correspondence
from $(a,J)$ witnessed by $b$, the condition
$[J,b]\le O(J)\le Z(J)$ and perfectness give $[J,b]=1$.
Thus, $J\unlhd C_H(b)$. If $K$ is the corresponding component,
$J\le\langle K,K^a\rangle$ forces $J=K$ or $J=K^a$;
as $a$ centralizes $J$, either gives $J=K$.
The proper sections of $H$ satisfy $\mathsf U$ and Hypothesis~S,
as noted above. Hence \cite[Theorem~1.7]{GilmanSolomon}
places $X$ in the restricted list.

For $J/Z(J)\cong\PSL_3(4)$, use the involution-centralizer
lists for the known simple group $X$.
Alternating groups and groups of odd Lie type have no such
component; see \cite[Table~4.5.1 and \S4.9]{GLS3} for the
latter. In characteristic two, if $a\in X$, then
$F^*(C_X(a))=O_2(C_X(a))$ by
\cite[(2.4)]{AschbacherSeitzInvolutions}, so
$E(C_X(a))=1$, contrary to the existence of $J$.
Thus, $a\notin X$, and the outer-involution list leaves only
$X\cong\PSL_3(16)$, with $a$ inducing a field involution
\cite[\S19]{AschbacherSeitzInvolutions},
with the correction to (19.1) in
\cite[p.~136]{AschbacherSeitzCorrections}.
For sporadic $X$, the possibilities are $Suz$, $He$, and $O'N$
\cite[Table~5.3]{GLS3}; see also
\cite[Table~1]{AschbacherSeitz}.
These groups, and the simple types in the cases $X=J$ and
$X$ a product of two factors, are all restricted in the sense
of \cite[p.~59, Theorems~1.7--1.8]{GilmanSolomon}.
This proves hypothesis~(c).

Apply Theorem~B. Its first alternative is $\mathsf U(G)$,
already excluded. Its second supplies a local component $K$
with
\[
 K/O(K)\cong\PSL_2(r^2),\qquad
 \langle b\rangle\in\Syl_2(\CC_G(K)).
\]
Reduction~\ref{item:rank-one-recognition} excludes this
alternative without any unbalancing-triple assumption on $K$.
The remaining alternative is Theorem~B(3): the correspondences
from $(x,L)$ are isomorphic and satisfy its Sylow-normalizer
condition. Lemma~3.5 of that paper, or the argument of
\cref{lp:lem:gs-criterion}, makes $L$ GS-maximal.
By \cref{lp:lem:gs-foote}, $(x,L)$ is pointed-maximal.
\end{proof}

Applying these reductions to a least counterexample leaves exactly
the alternatives already settled by recognition and the odd-core
calculations.

\begin{proof}[Proof of \cref{thm:UGT}]
Choose a counterexample $G$ of least order. Reduction~\ref{item:ugt-reduction}
gives $\mathsf C(G)$ and a pointed-maximal unbalancing triple
$(x,y,L)$ of one of the required types. The group $G$ is
unbalanced by the hypothesis of UGT, so
\cref{thm:pointed-recognition} applies: either $G$ is of odd Lie type,
$m_2(\CC_G(L))=1$, or $G\in\{A_9,A_{10},A_{11},J_2\}$.
Apply reduction~\ref{item:rank-one-recognition} in the rank-one
case. Every remaining group is allowed by UGT or excluded by
\cref{lem:small-odd-cores}, a contradiction.
\end{proof}

\begin{remark}[A shorter deduction and the formalized route]
\label{rem:shorter-formalized-route}
The reductions above also permit a shorter deduction of UGT.
The proof of reduction~\ref{item:ugt-reduction} obtains
GS-maximality of $L$, which implies Foote-maximality directly by
\cref{lp:lem:gs-foote} and the definition of maximality in
\cite[p.~426]{Foote}. Since $L/O(L)$ is $\PSL_2(q)$ or $A_7$,
it has $2$-rank two. Foote's Main Theorem therefore applies directly,
with the hereditary core condition supplied by the same reduction.
The remaining alternatives are handled by
reduction~\ref{item:rank-one-recognition} and the odd-core
calculations above. This deduction does not require
\cref{thm:P1}.
We retain the longer argument because AxiomProver formalized this
route through Solomon's maximal-$2$-component theory. The presentation
thus follows the formalized argument and also establishes the stronger
mirror-maximality conclusion of \cref{thm:P1}.
\end{remark}

\section*{Acknowledgements}
\noindent We thank Richard Lyons, Dan Nakano, and Ronald Solomon for their insights. Lyons's perspective on the proof routes and their
history has been especially valuable in placing this work in context.
Solomon's contributions to the classification, and in particular his
theory of maximal $2$-components, are fundamental to the argument
presented here.


\begin{thebibliography}{99}

\bibitem{Aschbacher1975}
M.~Aschbacher, \emph{On finite groups of component type},
Illinois J. Math. \textbf{19} (1975), no.~1, 87--115.
\doi{10.1215/ijm/1256050927}.

\bibitem{Aschbacher1977}
M.~Aschbacher, \emph{A characterization of Chevalley groups over
fields of odd order. I, II}, Ann. of Math. (2) \textbf{106}
(1977), no.~2, 353--398, and no.~3, 399--468; correction,
\textbf{111} (1980), no.~2, 411--414.
\doi{10.2307/1971100}; \doi{10.2307/1971063};
\doi{10.2307/1971101}.


\bibitem{AschbacherStatus}
M.~Aschbacher, \emph{The status of the classification of the finite
simple groups}, Notices Amer. Math. Soc. \textbf{51} (2004),
no.~7, 736--740.
\url{https://www.ams.org/journals/notices/200407/fea-aschbacher.pdf}.

\bibitem{Aschbacher2013}
M.~Aschbacher,
\emph{2-Fusion systems of component type},
lecture notes, Copenhagen, 2013.
\url{https://www.math.ku.dk/english/research/conferences/2013/groups2013/AschbacherNotes.pdf}.

\bibitem{ALSS}
M.~Aschbacher, R.~Lyons, S.~D.~Smith, and R.~Solomon,
\emph{The Classification of Finite Simple Groups: Groups of
Characteristic 2 Type}, Mathematical Surveys and Monographs,
vol.~172, American Mathematical Society, Providence, RI, 2011.


\bibitem{AschbacherSeitz}
M.~Aschbacher and G.~M.~Seitz, \emph{On groups with a standard
component of known type}, Osaka J. Math. \textbf{13} (1976),
no.~3, 439--482. \doi{10.18910/12268}.

\bibitem{AschbacherSeitzInvolutions}
M.~Aschbacher and G.~M.~Seitz, \emph{Involutions in Chevalley
groups over fields of even order}, Nagoya Math. J.
\textbf{63} (1976), 1--91. \doi{10.1017/S0027763000017438}.

\bibitem{AschbacherSeitzCorrections}
M.~Aschbacher and G.~Seitz,
\emph{Corrections to ``Involutions in Chevalley groups
over fields of even order''},
Nagoya Math. J. \textbf{72} (1978), 135--136.
\doi{10.1017/S0027763000018250}.

\bibitem{Burgoyne}
N.~Burgoyne, \emph{Finite groups with Chevalley-type components},
Pacific J. Math. \textbf{72} (1977), no.~2, 341--350.
\url{https://msp.org/pjm/1977/72-2/pjm-v72-n2-p06-s.pdf}.

\bibitem{ChengHeld1985}
Cheng Kai-Nah and D.~Held,
\emph{Finite groups with a standard-component of type
$L_3(4)$, II},
Rend. Sem. Mat. Univ. Padova \textbf{73} (1985), 147--167.
\url{https://www.numdam.org/item/RSMUP_1985__73__147_0.pdf}.

\bibitem{FeitThompson}
W.~Feit and J.~G.~Thompson, \emph{Solvability of groups of odd order},
Pacific J. Math. \textbf{13} (1963), no.~3, 775--1029.

\bibitem{Foote}
R.~Foote, \emph{Finite groups with maximal $2$-components of type
$L_2(q)$, $q$ odd}, Proc. London Math. Soc. (3) \textbf{37}
(1978), no.~3, 422--458. \doi{10.1112/plms/s3-37.3.422}.

\bibitem{GilmanSolomon}
R.~Gilman and R.~Solomon, \emph{Finite groups with small unbalancing
$2$-components}, Pacific J. Math. \textbf{83} (1979), no.~1, 55--106.
\url{https://msp.org/pjm/1979/83-1/pjm-v83-n1-p05-s.pdf}.

\bibitem{Goldschmidt}
D.~M.~Goldschmidt, \emph{$2$-signalizer functors on finite groups},
J. Algebra \textbf{21} (1972), no.~2, 321--340.
\doi{10.1016/0021-8693(72)90027-0}.

\bibitem{GorensteinFinite}
D.~Gorenstein, \emph{Finite Groups}, Harper \& Row, New York, 1968.

\bibitem{Gorenstein}
D.~Gorenstein, \emph{The Classification of Finite Simple Groups,
Vol.~1: Groups of Noncharacteristic 2 Type}, Plenum Press,
New York, 1983.

\bibitem{GLS1}
D.~Gorenstein, R.~Lyons, and R.~Solomon,
\emph{The Classification of the Finite Simple Groups,
Number~1: Part~I, Chapters~1--2},
Mathematical Surveys and Monographs, vol.~40.1,
American Mathematical Society, Providence, RI, 1994.
\url{https://doi.org/10.1090/surv/040.1}.

\bibitem{GLS2}
D.~Gorenstein, R.~Lyons, and R.~Solomon,
\emph{The Classification of the Finite Simple Groups, Number 2:
Part I, Chapter G, General Group Theory}, Mathematical Surveys and
Monographs, vol.~40.2, American Mathematical Society,
Providence, RI, 1996. \doi{10.1090/surv/040.2}.

\bibitem{GLS3}
D.~Gorenstein, R.~Lyons, and R.~Solomon,
\emph{The Classification of the Finite Simple Groups, Number 3:
Part I, Chapter A, Almost Simple $\mathcal K$-Groups},
Mathematical Surveys and Monographs, vol.~40.3,
American Mathematical Society, Providence, RI, 1998.
\doi{10.1090/surv/040.3}.

\bibitem{GLS8}
D.~Gorenstein, R.~Lyons, and R.~Solomon,
\emph{The Classification of the Finite Simple Groups, Number 8:
Part III, Chapters 12--17, The Generic Case, Completed},
Mathematical Surveys and Monographs, vol.~40.8,
American Mathematical Society, Providence, RI, 2018.
\doi{10.1090/surv/040.8}.

\bibitem{GLSErrata}
I.~Capdeboscq, D.~Gorenstein, R.~Lyons, and R.~Solomon,
\emph{Errata for The Classification of the Finite Simple Groups},
updated 3 March 2022.
\url{https://sites.math.rutgers.edu/~lyons/cfsg/er220303.pdf}.

\bibitem{GriessSolomon}
R.~L.~Griess, Jr., and R.~Solomon, \emph{Finite groups with
unbalancing $2$-components of $\{\widehat L_3(4),He\}$-type},
J. Algebra \textbf{60} (1979), no.~1, 96--125.

\bibitem{Harris}
M.~E.~Harris, \emph{$\mathrm{PSL}(2,q)$ type $2$-components and
the unbalanced group conjecture}, J. Algebra \textbf{68}
(1981), no.~1, 190--235.

\bibitem{KessarLinckelmann}
R.~Kessar and M.~Linckelmann, \emph{A block theoretic proof of
Thompson's $A\times B$-lemma}, Arch. Math. \textbf{117} (2021),
no.~5, 481--483. \doi{10.1007/s00013-021-01638-5}.

\bibitem{SolomonHistory}
R.~Solomon, \emph{A brief history of the classification of the finite
simple groups}, Bull. Amer. Math. Soc. (N.S.) \textbf{38} (2001),
no.~3, 315--352. \doi{10.1090/S0273-0979-01-00909-0}.

\bibitem{Solomon}
R.~Solomon, \emph{Maximal $2$-components in finite groups},
Comm. Algebra \textbf{4} (1976), no.~6, 561--594.
\doi{10.1080/00927877608822121}.

\bibitem{Walter}
J.~H.~Walter, \emph{The $B$-conjecture; characterization of
Chevalley groups}, Mem. Amer. Math. Soc. \textbf{61} (1986),
no.~345, iv+196 pp. \doi{10.1090/memo/0345}.

\end{thebibliography}
\end{document}